\documentclass[11pt]{article}

\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{
  pdftitle={Binary Fejér Rounding, Toeplitz Obstructions and Arithmetic Resonance},
  pdfauthor={Kerem Kat},
  pdfsubject={Cosine sums, discrepancy and quadratic character values}
}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\lmin}{\lambda_{\min}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\title{Binary Fejér Rounding, Toeplitz Obstructions and Arithmetic Resonance}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Round each prefix sum of the triangular Fej\'er coefficients $1-k/q$
to the nearest integer and take successive differences.  For odd $q$
this gives a binary word whose prefix errors are all smaller than
$1/2$ in modulus.  Nevertheless its cosine error has uniform norm at
least $c\sqrt q\log\log q$ along a subsequence.  We express the
derivative at $2\pi/3$ through three quadratic $L$-values and apply
Lamzouri's estimates for prime moduli.

The best uniform error over all binary words has order $\sqrt q$.
An exact Schur-product identity forces a negative Toeplitz eigenvalue
of this order for every word, and Spencer's discrepancy theorem gives
a matching upper bound.  For $q=2m+1$, every word selecting one
frequency from each pair $\{k,q-k\}$ has a cosine sum with minimum
at most $-0.3967\sqrt m+O(m^{1/4})$.  For the nearest-integer word
we evaluate the limsup of the normalized cubic trace and improve the
coefficient to $0.644894\ldots$ asymptotically.
\end{abstract}



\tableofcontents

\section{Introduction}

A rounding rule can keep the accumulated error below half a unit at
every step.  How well does the same rule control the error when the
coefficients are multiplied by \(\cos(kx)\)?  For the triangular
coefficients of the Fej\'er kernel, the nearest-integer rule produces
an unexpectedly large error near a third root of unity.  Other binary
choices achieve a smaller uniform order.  We determine this order
and study how the choice of a word affects the most negative value
of the resulting cosine sum.

\subsection{Rounding prefix sums}

Write \(f_A(x)=\sum_{a\in A}\cos(ax)\) for a finite set of positive
integers \(A\).  For an integer \(q\ge2\) and a binary word
\(u=(u_1,\ldots,u_{q-1})\in\{0,1\}^{q-1}\), define
\begin{equation}
 d_k=u_k-1+\frac{k}{q},\qquad
 D_u(x)=\sum_{k=1}^{q-1}d_k\cos(kx).
 \label{eq:rounding}
\end{equation}
Thus \(u_k\) rounds the triangular coefficient \(1-k/q\).  If
\(A_u=\{k:u_k=1\}\) and
\[
 W_q(x)=\sum_{k=1}^{q-1}\left(1-\frac{k}{q}\right)\cos(kx),
\]
then
\[
 f_{A_u}=W_q+D_u,\qquad
 1+2W_q(x)=\frac1q\left|\sum_{j=0}^{q-1}e^{ijx}\right|^2\ge0.
\]

Write \(R_0=0\) and \(R_j=\sum_{k=1}^jd_k\).  Rounding each sum
\(\sum_{k=1}^j(1-k/q)\) to the nearest integer and taking differences
gives the \emph{canonical word}.  For odd \(q\) there are no ties, so
\[
 u_j=1-\left\lfloor\frac{j(j+1)}{2q}+\frac12\right\rfloor
       +\left\lfloor\frac{(j-1)j}{2q}+\frac12\right\rfloor.
\]
For example, at \(q=5\) we obtain
\[
 (u_1,u_2,u_3,u_4)=(1,0,1,0),\qquad
 (d_1,d_2,d_3,d_4)=\tfrac15(1,-3,3,-1).
\]
The prefix errors are \(1/5,-2/5,1/5,0\).  In particular the total
error at \(x=0\) vanishes.  The following theorem describes what can
happen away from zero.

\begin{theorem}[Arithmetic resonance of the nearest-integer word]
\label{thm:resonance-intro}
For every odd \(q\ge3\), the canonical word satisfies
\[
 \max_{0\le j<q}|R_j|<1/2,\qquad
 \|D_u\|_\infty\le q^{1/2+o(1)}\quad(q\to\infty).
\]
For \(q=3p\) with \(p\equiv5\pmod{24}\) prime,
\[
 \limsup_{\substack{p\to\infty\\p\equiv5\ ({\rm mod}\ 24)}}
 \frac{\|D_u\|_\infty}{\sqrt{3p}\log\log(3p)}
 \ge\frac{e^\gamma}{4\sqrt2\,\pi},
\]
where \(\gamma\) is Euler's constant.
\end{theorem}

For \(q=3p\) the error itself is zero at \(x=2\pi/3\).
Its derivative detects three positive quadratic \(L\)-values.
\Cref{thm:canonical-lvalue-resonance} gives the exact identity.
The lower bound concerns the two-sided norm and leaves open the size
of the negative minimum on that subsequence.

\subsection{The Toeplitz obstruction}

Index rows and columns by \(0,\ldots,q-1\), and define
\begin{equation}
 (T_u)_{ii}=0,\qquad
 (T_u)_{ij}=\frac12d_{|i-j|}\quad(i\ne j).
 \label{eq:Tdef}
\end{equation}
When \(q\) is odd, call a word \emph{balanced} if
\(\sum_{k=1}^{q-1}u_k=(q-1)/2\), and \emph{complementary} if
\begin{equation}
 u_{q-k}=1-u_k\qquad(1\le k<q).
 \label{eq:complementary}
\end{equation}
A complementary word selects exactly one element of each pair
\(\{k,q-k\}\), so it is balanced and \(|A_u|=(q-1)/2\).  Throughout,
\(\|\cdot\|\) denotes the spectral norm of a matrix and \(\|\cdot\|_\infty\)
the supremum norm of a function on \(\R\).

The canonical word is complementary by \Cref{lem:canonical-identities}.
We first compare its norm with what can be achieved by allowing the
rounding choices to vary freely.  Even the negative part of \(D_u\)
must have size at least a constant times \(\sqrt q\).

\begin{theorem}[Finite square-root obstruction]\label{thm:sqrt-intro}
For \(q\ge2\), define
\[
 \mu_q=
 \begin{cases}
  q^{-1},&q\ \mathrm{odd},\\
  \bigl(q\cos^2(\pi/(2q))\bigr)^{-1},&q\ \mathrm{even}.
 \end{cases}
\]
Every \(u\in\{0,1\}^{q-1}\) satisfies
\begin{equation}
 -\lmin(T_u)\ge
 \frac{\sqrt{(1-\mu_q)^2+2/(q\sin^2(\pi/q))}-(1-\mu_q)}4.
 \label{eq:finite-main}
\end{equation}
In particular,
\begin{equation}
 -\lmin(T_u)
 \ge \frac{\sqrt{1+2/(q\sin^2(\pi/q))}-1}{4}
 \ge \frac{\sqrt q}{2\sqrt2\,\pi}-\frac14,
 \label{eq:finite-simple}
\end{equation}
and \(\min_xD_u(x)\le\lmin(T_u)\).
\end{theorem}

The exact order cannot be improved.

\begin{theorem}[Matching discrepancy rounding]\label{thm:matching-upper}
There is an absolute constant \(C\) such that, for every \(q\ge2\), some
word \(u\in\{0,1\}^{q-1}\) satisfies
\[
 \|D_u\|_\infty\le C\sqrt q,\qquad \|T_u\|\le C\sqrt q.
\]
If \(q\) is odd, the word may additionally be chosen complementary, hence
balanced.  Consequently the minima of \(-\lmin(T_u)\) and
\(-\min_xD_u(x)\), over all words, and over balanced or complementary words
when \(q\) is odd, are \(\Theta(\sqrt q)\).
\end{theorem}

The lower bound rests on \eqref{eq:finite-schur-identity}.
Boolean idempotence and Schur positivity also appear in the work of
Jin--Milojevi\'c--Tomon--Zhang \cite{JMTZ}.  Here a sign-step Gram
matrix cancels the linear part of the squared error, leaving a circulant
matrix whose least eigenvalue is explicit.  The subtraction of the
smallest eigenvalue of the Gram matrix improves the finite bound.

Kolountzakis \cite[pp.~161--162]{KolountzakisRounding} used discrepancy
rounding of the Fej\'er kernel to obtain \(O(\sqrt q)\) uniform error.
We apply Spencer's rounding and sampling argument
\cite[Corollary~8 and \S5]{Spencer} to the differences of paired cosines.
This enforces complementarity for odd \(q\). Earlier binary restrictions in
the study of nonnegative trigonometric polynomials include those on
spectral factors considered by Prouza \cite{Prouza}.

\subsection{Complementary selectors}

The nonnegative Fej\'er kernel gives
\(\min D_u\le\min f_{A_u}+1/2\).  A large negative error alone need
not give a large negative cosine sum, since the kernel can be large
at the same point.

Chowla \cite{Chowla} conjectured that \(-\min f_A\gg\sqrt{|A|}\)
for all finite nonempty sets of positive integers.  A prime-square
construction \cite[Theorem~1]{PrimeSquare} disproves this conjecture,
so the restrictions on the frequencies matter.
Kolountzakis \cite[Theorem~2]{Kolountzakis} obtained a linear bound
\(-\min f_A\gg\varepsilon^2|A|\) for
\(\max A\le(2-\varepsilon)|A|\) and \(\varepsilon>3/|A|\).
The same paper records examples with \(\max A\le2|A|\) and
\(-\min f_A=O(\sqrt{|A|})\).  Complementarity specifies a class at
this latter density in which each nonzero residue modulo \(q\)
occurs exactly once among the signed frequencies.

\begin{theorem}[Complementary cosine sums]
\label{thm:complementary-transfer}
Let \(q=2m+1\ge3\), let \(u\) be complementary, and put
\(K=-\min_x f_{A_u}(x)\).  There is an absolute constant \(C\) such that
\begin{equation}
 K\ge 0.3967\sqrt{q/2}-Cq^{1/4}.
 \label{eq:complementary-rate}
\end{equation}
In particular,
\begin{align}
 \liminf_{\substack{q\to\infty\\ q\ \mathrm{odd}}}
 \min_{u\ \mathrm{complementary}}\frac{-\min_x f_{A_u}(x)}{\sqrt q}
 &\ge\frac{0.3967}{\sqrt2},\label{eq:complementary-main}\\
 \min_x f_{A_u}(x)&\le-0.3967\sqrt{|A_u|}+O(|A_u|^{1/4}).
 \label{eq:complementary-cardinality}
\end{align}
\end{theorem}

\begin{corollary}[Order sharpness inside the complementary class]
\label{cor:complementary-sharp}
For every odd \(q\ge3\) there is a complementary word with
\[
 \min_{x\in\R}f_{A_u}(x)\ge-\frac12-C\sqrt q,
\]
where \(C\) is the constant of \Cref{thm:matching-upper}.
Consequently \(\max_u\min_x f_{A_u}(x)=-\Theta(\sqrt m)\) over
complementary words of length \(2m\).
\end{corollary}

We use two ways of controlling the Fej\'er peak.
The first evaluates the error at the most negative antiperiodic
Fourier mode.  The loss is small if the partial sums of the errors
are controlled.  The second works for every complementary selector.
It compares the nonnegative polynomial \(K+f_{A_u}\) with half the
Fej\'er kernel on shifted grids, then uses a mixed derivative of
the resulting correlation to improve the constant.

For the canonical word the quadratic phases in the prefix errors
produce a nonzero limsup for \(q^{-5/2}\operatorname{tr}(T_u^3)\).
\Cref{thm:canonical-phase} evaluates it explicitly.  An additional
moment involving the first cosine mode yields
\[
 \liminf_{\substack{q\to\infty\\q\ \mathrm{odd}}}
 \frac{-\lmin(T_u)}{\sqrt q}\ge 0.228004\ldots .
\]
The prefix estimate then gives
\(\liminf_{q\to\infty,\ q\ \mathrm{odd}}(-\min f_{A_u})/\sqrt{|A_u|}
\ge0.644894\ldots\) by \Cref{cor:canonical-chowla}.
All numerical expansions of the resulting constants are truncated.

\Cref{tab:proofs} separates the bounds for arbitrary words from those
that use complementarity or the nearest-integer rule.
\Cref{sec:scope} discusses sharpness and open questions.

\begin{table}[htbp]
\centering
\caption{Proofs by rounding rule and quantity controlled.}\label{tab:proofs}
\small
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
Result & Proof & Main ingredients \\
\midrule
Uniform lower bound & \Cref{sec:reduction,sec:square-root} & Toeplitz domination and Schur products \\
Matching upper bound & \Cref{sec:discrepancy} & Discrepancy on a grid \\
Complementary minimum & \Cref{sec:complementary-transfer} & Shifted grids and correlation \\
Canonical resonance & \Cref{sec:canonical-phase} & Quadratic \(L\)-values \\
Canonical minimum & \Cref{sec:cubic,sec:gram} & Cubic trace and a mixed moment \\
\bottomrule
\end{tabularx}
\end{table}

\section{Toeplitz domination}\label{sec:reduction}

The following standard moment argument is the only Toeplitz input needed for
the finite obstruction \cite{GrenanderSzego}.

\begin{lemma}[Toeplitz domination]\label{lem:toeplitz-domination}
For every binary word \(u\),
\[
 \min_{x\in\mathbb R}D_u(x)\le\lmin(T_u).
\]
\end{lemma}

\begin{proof}
The polynomial \(D_u\) has mean zero, so \(\min_xD_u(x)\le0\).  Hence
\(L=-\min_xD_u(x)\ge0\).  For every
\(\xi=(\xi_0,\ldots,\xi_{q-1})\in\mathbb C^q\), the Toeplitz moment identity gives
\[
 \xi^*(LI+T_u)\xi
 =\int_0^{2\pi}\left|\sum_{j=0}^{q-1}\xi_je^{ijx}\right|^2
 (L+D_u(x))\,\frac{dx}{2\pi}\ge0.
\]
Thus \(LI+T_u\succeq0\), so
\(\lmin(T_u)\ge-L=\min_xD_u(x)\).
\end{proof}

\section{A Schur-product obstruction}\label{sec:square-root}

At lag \(k\), put \(t=k/q\).  The two possible errors are \(t\) and
\(t-1\), so their squares both satisfy
\(d_k^2=t(1-t)+(2t-1)d_k\).  The variance term \(t(1-t)\)
is independent of the word.  To isolate it in a positive semidefinite
matrix we need to cancel the linear term using entrywise multiplication
by \(1-2t\).  The crucial point is that these multipliers themselves
form a Gram matrix.

Index
rows and columns by \(0,\ldots,q-1\), and define
\begin{equation}
 H_{ij}=1-\frac{2|i-j|}{q},
 \qquad
 V_{ii}=0,
 \qquad
 V_{ij}=\frac14\frac{|i-j|}{q}
       \left(1-\frac{|i-j|}{q}\right)\quad(i\ne j).
 \label{eq:HV}
\end{equation}

\begin{lemma}[Sign-step and variance spectra]\label{lem:finite-spectra}
The matrix \(H\) is positive semidefinite and
\[
 \lmin(H)=\mu_q.
\]
The matrix \(V\) is circulant.  Its eigenvalue at the constant vector is
\((q^2-1)/(24q)\), while at the nonconstant Fourier modes
\(r=1,\ldots,q-1\) its eigenvalues are
\begin{equation}
 \nu_r=-\frac1{8q\sin^2(\pi r/q)}.
 \label{eq:V-spectrum}
\end{equation}
Consequently \(\lmin(V)=-1/(8q\sin^2(\pi/q))\).
\end{lemma}

\begin{proof}
For \(0\le i,\ell<q\), let \(s_i(\ell)=1\) when \(\ell\ge i\) and
\(s_i(\ell)=-1\) otherwise.  The vectors \(s_i\) and \(s_j\) disagree in
exactly \(|i-j|\) coordinates, so, for the matrix \(S\) with rows \(s_i\),
\[
 H=\frac1qSS^T\succeq0.
\]
Let \(\Delta\) be the signed-cycle incidence matrix whose rows are
\(e_i-e_{i+1}\) for \(0\le i<q-1\) and \(e_0+e_{q-1}\).  Since
\(s_i-s_{i+1}=2e_i\) and \(s_0+s_{q-1}=2e_{q-1}\), one has
\(\Delta S=2I\), so \(S=2\Delta^{-1}\).  The
antiperiodic Fourier vectors \((1,z,\ldots,z^{q-1})\), where \(z^q=-1\),
diagonalize \(\Delta^T\Delta\), giving the squared singular values
\[
 4\sin^2\left(\frac{(2r+1)\pi}{2q}\right),
 \qquad 0\le r<q.
\]
The largest is \(4\) for odd \(q\) and
\(4\cos^2(\pi/(2q))\) for even \(q\).  The
eigenvalues of \(H=q^{-1}SS^T=4q^{-1}(\Delta^T\Delta)^{-1}\) are four times
the reciprocal squared singular values of \(\Delta\), divided by \(q\).  Thus
\(\lmin(H)=\mu_q\).

For \(0\le k<q\), put \(v_k=k(q-k)/(4q^2)\).  Since
\(v_k=v_{q-k}\), equation \eqref{eq:HV} says exactly that \(V\) is the
circulant matrix generated by \((v_0,\ldots,v_{q-1})\).  Summation gives
\[
 \sum_{k=0}^{q-1}v_k=\frac{q^2-1}{24q}.
\]
If \(\omega^q=1\) and \(\omega\ne1\), differentiating the finite geometric
sum twice before substituting \(\omega\) gives
\[
 \sum_{k=1}^{q-1}k(q-k)\omega^k
 =\frac{2q\omega}{(1-\omega)^2}.
\]
With \(\omega=e^{2\pi ir/q}\), the right-hand side is
\(-q/(2\sin^2(\pi r/q))\).  Division by \(4q^2\) proves
\eqref{eq:V-spectrum}.  Its smallest value occurs at \(r=1,q-1\).
\end{proof}

\begin{proof}[Proof of \Cref{thm:sqrt-intro}]
Since \(T_u\) has zero diagonal, \(\operatorname{tr}T_u=0\) and hence
\(\lmin(T_u)\le0\).  Write \(\alpha=-\lmin(T_u)\ge0\), so
\(K=T_u+\alpha I\succeq0\).  By \Cref{lem:finite-spectra},
\(P=H-\mu_qI\succeq0\).  The Schur product theorem therefore makes both
\(K\circ K\) and \(K\circ P\) positive semidefinite.

For \(t=k/q\), binary integrality is equivalent to the exact identity
\begin{equation}
 d_k^2=t(1-t)+(2t-1)d_k.
 \label{eq:binary-square}
\end{equation}
Since \(H_{ij}=1-2t\) and \((T_u)_{ij}=d_k/2\) at distance \(k>0\),
\eqref{eq:binary-square} gives the entrywise matrix identity
\begin{equation}
 K\circ K+\frac12K\circ P
 =V+\left(\alpha^2+\frac{1-\mu_q}{2}\alpha\right)I\succeq0.
 \label{eq:finite-schur-identity}
\end{equation}
Testing its bottom eigenvalue and using \eqref{eq:V-spectrum} yields
\[
 \alpha^2+\frac{1-\mu_q}{2}\alpha
 \ge\frac1{8q\sin^2(\pi/q)}.
\]
Solving this quadratic for its nonnegative root proves
\eqref{eq:finite-main}.

Because \(\mu_q\ge0\), the proved inequality also implies
\(\alpha^2+\alpha/2\ge1/(8q\sin^2(\pi/q))\), which gives the first
inequality in \eqref{eq:finite-simple}.
The second follows from \(\sin(\pi/q)\le\pi/q\) and
\(\sqrt{1+x}\ge\sqrt{x}\).  Finally,
\Cref{lem:toeplitz-domination} gives
\(\min_xD_u(x)\le\lmin(T_u)=-\alpha\).
\end{proof}

\begin{remark}[What the finite factorization captures]\label{rem:integrality}
The fractional choice \(u_k=1-k/q\) makes \(d_k=0\), so integrality is
essential.  Identity \eqref{eq:finite-schur-identity} uses
\(u_k^2=u_k\) and positivity simultaneously.  The sign-step mask cancels the
linear Boolean term, while the surviving variance becomes the explicit
circulant \(V\).  No limiting profile or unrecorded threshold is involved.
Subtracting \(\mu_q I\) improves the finite estimate.  Taking \(H\) itself
already proves the simpler first bound in \eqref{eq:finite-simple}.
For \(q=2\) the bound \eqref{eq:finite-main} is attained since \(\mu_2=1\),
\(d_1=\pm1/2\), and \(-\lmin(T_u)=1/4\) equals the right-hand side.
\end{remark}

\section{Matching upper bounds by discrepancy}\label{sec:discrepancy}

A linear number of sample points controls the entire cosine polynomial
by Bernstein's inequality.  This makes it possible to round the
coefficients while keeping every sampled error on the square-root scale.

We next use Spencer's fractional-rounding form of matrix discrepancy.

\begin{lemma}[Fractional discrepancy rounding]\label{lem:linear-discrepancy}
For each fixed \(\kappa\ge1\) there is \(C_\kappa\) with the following
property.  If \(\Phi\) is a real \(m\)-by-\(n\) matrix,
\(n\le m\le\kappa n\), and \(|\Phi_{jk}|\le1\), then every
\(p\in[0,1]^n\) has a rounding \(u\in\{0,1\}^n\) such that
\[
 \|\Phi(u-p)\|_\infty\le C_\kappa\sqrt n.
\]
\end{lemma}

\begin{proof}
Pad \(\Phi\) with zero columns to an \(m\)-by-\(m\) matrix and pad \(p\)
arbitrarily in the added coordinates.  Spencer's fractional-rounding
corollary \cite[Corollary~8]{Spencer} rounds the resulting point in
\([0,1]^m\) to a vertex of the cube while changing every one of the \(m\)
linear forms by \(O(\sqrt m)\).  Restricting the rounded vector to the first
\(n\) coordinates gives
\[
 \|\Phi(u-p)\|_\infty=O(\sqrt m)=O_\kappa(\sqrt n).
\]
\end{proof}

\begin{proof}[Proof of \Cref{thm:matching-upper}]
Put \(n=q-1\), \(p_k=1-k/q\), and \(M=8n\), and let
\(\theta_j=2\pi j/M\) for \(0\le j<M\).  We first produce a word with
\begin{equation}
 \Gamma:=\max_{0\le j<M}|D_u(\theta_j)|=O(\sqrt n).
 \label{eq:grid-max}
\end{equation}
For general \(q\), apply \Cref{lem:linear-discrepancy} with \(\kappa=8\) to
the real \(M\)-by-\(n\) matrix \(\Phi_{jk}=\cos(k\theta_j)\).  Since
\(D_u(\theta_j)=(\Phi(u-p))_j\), the rounded word satisfies
\(\Gamma\le C_8\sqrt n\).

For odd \(q=2m+1\), round only the first half of the word.  A complementary
word has \(d_{q-k}=-d_k\), so
\[
 D_u(x)=\sum_{k=1}^{m}d_k\bigl[\cos(kx)-\cos((q-k)x)\bigr].
\]
Apply \Cref{lem:linear-discrepancy} with \(\kappa=16\) to the
\(M\)-by-\(m\) matrix with entries
\(\frac12[\cos(k\theta_j)-\cos((q-k)\theta_j)]\in[-1,1]\) and to
\((p_1,\ldots,p_m)\).  This rounds \(u_1,\ldots,u_m\), and setting
\(u_{q-k}=1-u_k\) completes a complementary word with
\(\Gamma\le2C_{16}\sqrt m\).

In either case, Bernstein's inequality for trigonometric polynomials of
degree at most \(n\) \cite[Chapter~X, \S3]{Zygmund} gives
\(\|D_u'\|_\infty\le n\|D_u\|_\infty\).  Every point of the circle is
within \(\pi/M\) of the grid, so
\[
 \|D_u\|_\infty
 \le\Gamma+\frac{\pi n}{M}\|D_u\|_\infty
 =\Gamma+\frac\pi8\|D_u\|_\infty.
\]
Thus \(\|D_u\|_\infty=O(\sqrt q)\).

Finally, the Toeplitz moment identity in
\Cref{lem:toeplitz-domination} gives, for every \(\xi\in\C^q\),
\[
 |\xi^*T_u\xi|
 \le\|D_u\|_\infty\|\xi\|_2^2.
\]
Hence \(\|T_u\|\le\|D_u\|_\infty=O(\sqrt q)\).  Combining this construction
with \Cref{thm:sqrt-intro} proves the \(\Theta(\sqrt q)\) assertions.
\end{proof}

\begin{proof}[Proof of \Cref{cor:complementary-sharp}]
Let \(u\) be the complementary word of \Cref{thm:matching-upper}.  Since
\(W_q\ge-1/2\),
\[
 f_{A_u}=W_q+D_u\ge-\frac12-\|D_u\|_\infty\ge-\frac12-C\sqrt q.
\]
As \(q=2|A_u|+1\), the right-hand side is at least \(-C'\sqrt{|A_u|}\) for an
absolute \(C'\).  The upper estimate for the extremal value is
\eqref{eq:complementary-cardinality}.
\end{proof}

\section{Transfer for complementary selectors}
\label{sec:complementary-transfer}

Throughout this section, \(q=2m+1\ge3\) is odd and \(u\) satisfies
\eqref{eq:complementary}.  Then \(|A_u|=m\) and
\begin{equation}
 d_{q-k}=-d_k\qquad(1\le k<q).
 \label{eq:antisymmetric-error}
\end{equation}
It is convenient to write
\begin{equation}
 B_q(x):=W_q(x)+\frac12
 =\frac{\sin^2(qx/2)}{2q\sin^2(x/2)}
 \label{eq:normalized-fejer}
\end{equation}
and to use the odd half-grid
\begin{equation}
 x_j=\frac{(2j+1)\pi}{q},\qquad 0\le j<q.
 \label{eq:odd-half-grid}
\end{equation}

The periodic grid \(y_l=2\pi l/q\), \(0\le l<q\), and the half-grid
\(x_j\) play different roles.  Complementarity makes \(D_u(y_l)=0\).
At \(x_j\), the same pairing gives the exact eigenvalues of \(2T_u\).
\Cref{fig:complementary-grids} illustrates these two sampling rules.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\linewidth]{output/public/figures/complementary-grids.png}
 \caption{The two grids for \(q=5\), with angles in units of \(\pi/5\).
 The even positions are the fifth roots of unity, where \(D_u=0\).
 The odd positions are the fifth roots of \(-1\), where the values of
 \(D_u\) are the eigenvalues of \(2T_u\), with multiplicity.
 Both identities hold for every complementary word.}
 \label{fig:complementary-grids}
\end{figure}

\subsection{The half-grid and prefix errors}

\begin{lemma}[Exact antisymmetric half-grid]
\label{lem:complementary-half-grid}
Let \(w_1,\ldots,w_{q-1}\in\R\) satisfy \(w_{q-k}=-w_k\), and let \(T_w\)
be the zero-diagonal Toeplitz matrix with off-diagonal entries
\(w_{|r-s|}/2\).  The vectors
\[
 v^{(j)}=q^{-1/2}(1,e^{ix_j},\ldots,e^{i(q-1)x_j})^{\mathsf T}
\]
diagonalize \(2T_w\), with eigenvalues
\[
 D_w(x_j)=\sum_{k=1}^{q-1}w_k\cos(kx_j).
\]
In particular, if \(\alpha=-\lambda_{\min}(T_u)\), then
\begin{equation}
 \min_{0\le j<q}D_u(x_j)
 =2\lambda_{\min}(T_u)=-2\alpha.
 \label{eq:half-grid-minimum}
\end{equation}
\end{lemma}

\begin{proof}
Put \(z=e^{ix_j}\), so \(z^q=-1\).  In row \(r\), division by \(z^r\)
gives
\[
 \sum_{s\ne r}w_{|r-s|}z^{s-r}
 =\sum_{k=1}^{r}w_kz^{-k}
  +\sum_{k=1}^{q-1-r}w_kz^k.
\]
Since \(z^{-k}=-z^{q-k}\) and \(w_{q-k}=-w_k\), the first sum is
\(\sum_{\ell=q-r}^{q-1}w_\ell z^\ell\).  The two ranges therefore combine
to \(\sum_{k=1}^{q-1}w_kz^k\).  Pairing \(k\) with \(q-k\) shows that this
real number is \(D_w(x_j)\).  The displayed vectors are an orthonormal
basis, which proves both assertions.
\end{proof}

\begin{proposition}[Complementary prefix bridge]
\label{prop:complementary-prefix-bridge}
Let \(u\) be complementary, put
\[
 R_0=0,\qquad R_j=\sum_{k=1}^jd_k\quad(1\le j<q),
 \qquad
 Q_u(z)=\sum_{j=1}^{q-2}R_jz^j,
\]
and define
\[
 H_u=\max_{0\le r<q}
 \left|Q_u\left(e^{(2r+1)\pi i/q}\right)\right|,
 \qquad
 S_u=\sum_{j=1}^{q-2}|R_j|.
\]
If
\(\alpha=-\lambda_{\min}(T_u)\) and
\(K=-\min_xf_{A_u}(x)\), then
the finite square-root obstruction gives \(\alpha>0\), and
\begin{equation}
 K\ge2\alpha+\frac12-\frac{H_u^2}{2q\alpha^2}
 \ge2\alpha+\frac12-\frac{S_u^2}{2q\alpha^2}.
 \label{eq:complementary-prefix-bridge}
\end{equation}
In particular, if \(\max_j|R_j|\le M\), the last correction is at most
\(M^2(q-2)^2/(2q\alpha^2)\).
\end{proposition}

\begin{proof}
Complementarity implies balance, so \(R_{q-1}=0\).  Summation by parts
gives
\[
 P_u(z):=\sum_{k=1}^{q-1}d_kz^k=(1-z)Q_u(z).
\]
Choose a half-grid point \(x_*\) at which
\(D_u(x_*)=-2\alpha\), as supplied by
\eqref{eq:half-grid-minimum}, and put \(z_*=e^{ix_*}\).
The pairing \(d_{q-k}=-d_k\), \(z_*^q=-1\), shows that
\(P_u(z_*)=D_u(x_*)=-2\alpha\) is real.  Hence
\[
 |Q_u(z_*)|^2
 =\frac{\alpha^2}{\sin^2(x_*/2)},\qquad
 B_q(x_*)=\frac{|Q_u(z_*)|^2}{2q\alpha^2}.
\]
Since \(f_{A_u}=B_q-1/2+D_u\), evaluation at \(x_*\) proves the first
inequality.  The second follows from \(H_u\le S_u\), and the final assertion
from \(S_u\le M(q-2)\).
\end{proof}

\subsection{Interpolation at the roots of unity}

We now seek a uniform bound without an assumption on prefix errors.
Set \(m=|A_u|\), \(K=-\min_x f_{A_u}(x)\), and
\[
 G=K+f_{A_u},\qquad B=B_q,\qquad
 \mathcal P(x)=P_u(e^{ix})=\sum_{k=1}^{q-1}d_ke^{ikx}.
\]
Thus \(G=B+K-1/2+\operatorname{Re}\mathcal P\).

\begin{lemma}[Exact values at the \(q\)-th roots]
\label{lem:root-values}
Let \(q\) be odd, let \(u\) be complementary, and for \(l\in\Z\) put
\[
 s_l=\sum_{k=1}^{q-1}d_k\sin\frac{2\pi lk}q.
\]
Then \(\sum_{k=1}^{q-1}d_k\cos(2\pi lk/q)=0\) for every \(l\), and for
\(1\le l\le q-1\),
\begin{equation}
 f_{A_u}\!\left(\frac{2\pi l}q\right)=-\frac12,
 \qquad
 f_{A_u}'\!\left(\frac{2\pi l}q\right)=-\frac q2\,s_l.
 \label{eq:root-values}
\end{equation}
\end{lemma}

\begin{proof}
Under \(k\mapsto q-k\), \(d_k\) changes sign by
\eqref{eq:antisymmetric-error}, \(\cos(2\pi lk/q)\) is invariant, and
\(\sin(2\pi lk/q)\) changes sign.  Pairing \(k\) with \(q-k\) therefore
gives \(\sum_kd_k\cos(2\pi lk/q)=0\), which is \(D_u(2\pi l/q)=0\).  Since
\(1+2W_q(2\pi l/q)=0\) for \(q\nmid l\), the identity \(f_{A_u}=W_q+D_u\)
gives \(f_{A_u}(2\pi l/q)=-1/2\).

For the derivative, write \(u_k=(1-k/q)+d_k\) in
\(f_{A_u}'(x)=-\sum_{k=1}^{q-1}u_kk\sin(kx)\) and evaluate at
\(x=2\pi l/q\).  The summand \(k(1-k/q)\sin(2\pi lk/q)\) changes sign
under \(k\mapsto q-k\), so those terms cancel.  The product
\(d_k\sin(2\pi lk/q)\) is invariant under \(k\mapsto q-k\), so
\[
 \sum_kkd_k\sin\frac{2\pi lk}q
 =\sum_k(q-k)d_k\sin\frac{2\pi lk}q
 =\frac q2\sum_kd_k\sin\frac{2\pi lk}q=\frac q2s_l.
\]
This proves the second identity in \eqref{eq:root-values}.
\end{proof}

\begin{proposition}[Uniform comparison with the kernel]
\label{prop:effective-edge}
For every complementary selector,
\begin{equation}
 \|\mathcal P\|_\infty\ll\sqrt{qK}+K\log^2 q.
 \label{eq:effective-edge}
\end{equation}
In particular, when \(K\le\sqrt q\),
\begin{equation}
 \|\mathcal P\|_\infty+\|G-B\|_\infty\ll q^{3/4}.
 \label{eq:effective-edge-kappa}
\end{equation}
\end{proposition}

\begin{proof}
The Fej\'er--Riesz theorem factors the nonnegative polynomial \(G\)
as \(|Z|^2\), with analytic frequencies \(0,\ldots,q-1\).
By \Cref{lem:root-values},
\[
 |Z(0)|^2=K+m,\qquad |Z(y_l)|^2=K-1/2\quad(0<l<q).
\]
For any polynomial \(U\) with these analytic frequencies, discrete
Fourier inversion gives
\[
 U(x)=\sum_{l=0}^{q-1}U(y_l)L(x-y_l),\qquad
 L(x)=q^{-1}\sum_{k=0}^{q-1}e^{ikx}.
\]
The squared moduli of the weights sum to one by orthogonality.
Ordering the points by distance to \(x\) on the circle, the geometric
series bounds the \(j\)-th largest weight in modulus by \(O(1/j)\),
so the sum of moduli is \(O(\log q)\).  For
\(\delta_l=\min(l,q-l)\), \(0<l<q\), one has
\[
 |L'(y_l)|=\frac{1}{2|\sin(\pi l/q)|}\ll q/\delta_l,\qquad
 |L'(0)|\le q.
\]
Differentiating the interpolation formula for \(Z\), separating
the value at zero and using \(K\le m\), gives
\[
 |Z'(y_l)|\ll q(\sqrt q/\delta_l+\sqrt K\log q)
 \qquad(0<l<q).
\]
Now \(\mathcal P(0)=0\), and \eqref{eq:root-values} gives
\[
 |\mathcal P(y_l)|=2|G'(y_l)|/q\le4|Z(y_l)Z'(y_l)|/q
 \ll\sqrt{qK}/\delta_l+K\log q\qquad(0<l<q).
\]
Interpolate \(\mathcal P\).  Cauchy--Schwarz and
\(\sum_{l=1}^{q-1}\delta_l^{-2}=O(1)\) bound the contribution of the
first term by \(O(\sqrt{qK})\).  The sum of the moduli of the weights
bounds the second contribution by \(O(K\log^2 q)\).  This proves both
assertions.
\end{proof}

\subsection{The shifted-grid correlation}

On the periodic grid all the error values vanish, and on the odd
half-grid the kernel may hide the most negative error.  We therefore
translate the grid by a variable angle.  Pairing samples at opposite
displacements from that angle lets us use the fact that the signed
frequencies cover the nonzero residues exactly once.

\begin{theorem}[Shifted grids]\label{thm:shifted-grid}
Every complementary selector satisfies
\[
 K\ge\sqrt{\frac{27(3\sqrt3+2\pi)}{64\pi^3}}\,\sqrt m-O(m^{1/4}).
\]
\end{theorem}

\begin{proof}
We may assume \(K\le\sqrt q\), since the displayed bound is immediate
otherwise.
For fixed \(z>0\) put \(t=z/q\) and \(\theta=t/2\).  Define
\(S(U)=q^{-1}\sum_{l=0}^{q-1}U(\theta+y_l)U(\theta-y_l)\).
Orthogonality gives a sum of squares of the coefficients of
\(U(\theta+\cdot)\) folded modulo \(q\), with no complex conjugation.
The signed frequencies of \(f_{A_u}\) represent all nonzero residues once,
so \(S(G)=K^2+f_{A_u}(t)/2\). By \eqref{eq:effective-edge-kappa}, \(G\ge B-O(q^{3/4})\).
Since \(G,B\ge0\) and \(B\) has mean
\(1/2\) on each shifted grid, \(S(G)\ge S(B)-O(q^{3/4})\).
Indeed the product of two positive parts \((B_i-e)_+\) is at least
\(B_1 B_2-e(B_1+B_2)\) for \(e\ge0\).

For \(B\) the folded coefficient at \(k\) is
\(((1-r)e^{izr/2}+r e^{iz(r-1)/2})/2\) with \(r=k/q\).
Summing its square by a Riemann integral gives
\begin{align*}
 S(B)/q&=\tfrac14\int_0^1
 ((1-r)e^{izr/2}+r e^{iz(r-1)/2})^2\,dr+O(q^{-1})\\
 &=\frac{z-\sin z+2\sin(z/2)-z\cos(z/2)}{z^3}+O(q^{-1}).
\end{align*}
Also \(f_{A_u}(t)/(2q)=(1-\cos z)/(2z^2)+O(q^{-1/4})\) by the
uniform comparison and \eqref{eq:normalized-fejer}. Subtracting gives
\[
 K^2/q\ge
 \frac{(1-\cos(z/2))(2\sin(z/2)-z\cos(z/2))}{z^3}
 -O(q^{-1/4}).
\]
Take \(z=4\pi/3\), use \(q=2m+1\), and factor the difference of
squares to conclude.
\end{proof}

\subsection{A derivative improvement}

The preceding comparison discards how fast the error varies.
A nonnegative function with a large derivative must retain some mass
nearby.  We apply this observation at opposite shifts, where the
correlation of the errors is small but that of their derivatives is
bounded away from zero.  The choice \(s=11/5\) puts \(z=2s\) close to
the large values of the last trigonometric quotient and leaves enough
room for a rational estimate of the derivative contribution.

\begin{proposition}[Mixed derivative bound]\label{prop:shifted-derivatives}
For every complementary selector with \(q=2m+1\) we have
\[
 K\ge 0.3967\sqrt m-O(m^{1/4}).
\]
\end{proposition}

\begin{proof}
Again assume \(K\le\sqrt q\).  With \(l\) uniform on
\(\{0,\ldots,q-1\}\), put
\[
 Y_l(s)=q^{-1/2}(G-B)((2\pi l+s)/q),\qquad
 \mu=(K-1/2)/\sqrt q.
\]
Write
\[
 C(z)=\frac{2\sin(z/2)-z\cos(z/2)}{z^3},\qquad C(0)=1/12.
\]
For fixed real \(s,t\),
\begin{equation}\label{eq:grid-gram}
 \mathbb E Y_l(s)Y_l(t)
 =\mu^2+2\sin(s/2)\sin(t/2) C(s-t)+O(q^{-1/4}).
\end{equation}
This holds also after taking any fixed derivatives on both sides.
Indeed write \(r=k/q\) and \(w=r(1-r)\).  The folded coefficient
of \(Y_l(s)\) at \(0<k<q\) is \(d_k(e^{irs}-e^{i(r-1)s})/(2\sqrt q)\).
Its constant coefficient is \(\mu\).  In Parseval's identity replace \(d_k^2=w+(2r-1)d_k\) by \(w\). Every discarded
term is a fixed linear combination of \(q^{-1-j}\mathcal P^{(j)}(a/q)\)
for fixed \(j,a\), hence \(O(q^{-1/4})\) by Bernstein and the preceding
interpolation bound. Riemann summation and
\(\int_0^1 w e^{i(r-1/2)z}\,dr=2C(z)\) give \eqref{eq:grid-gram}.

Take \(s=\pm11/5\). Write \(Y=Y_l\) temporarily and define
\[
 M_l(s)=\max\left(|Y'(s)|,\,2\sum_{j\ge2}|Y^{(j)}(s)|/j!\right),
 \qquad e_l(s)=\sup_{|h|\le1}(-Y(s+h))_+ .
\]
The bound on \(G-B\) and \(G\ge0\), together with Fej\'er decay,
give \(e_l(s)\ll\min(q^{1/4},\sqrt q/(1+\delta_l^2))\).
Here \(\delta_0=0\).  Indeed \(G\ge0\) gives the bound from
\(q^{-1/2}B\), and for \(\delta_l>0\) the distance of
\((2\pi l+s+h)/q\) to \(2\pi\Z\) is \(\gg\delta_l/q\).
Summing the decay bound gives \(\mathbb E e_l(s)\ll q^{-1/2}\).

Up to \(O(q^{-1/4})\), the squared \(L^2(l)\) norms of \(Y'(s)\)
and \(Y''(s)\) are respectively
\[
 1/40+\cos(s)/60<.124^2,\qquad
 1/120+(1-\cos s)/280<.119^2 .
\]
These follow by integrating
\(w|r^j e^{irs}-(r-1)^j e^{i(r-1)s}|^2/4\) for \(j=1,2\).
For every \(j\ge3\) the squared norm is bounded by the same discrete
sum with the modulus replaced by \(r^3+(1-r)^3\), independently of
\(j\). Using the replacement of \(d_k^2\) above gives
\[
 \frac14\int_0^1 w(1-3w)^2\,dr+O(q^{-1/4})
 =13/1680+O(q^{-1/4}).
\]
Since \(2\sum_{j\ge3}1/j!<.437\), the triangle inequality gives
\(\mathbb E M_l(s)^2\le .124^2+(.119+.437\cdot .088)^2+
O(q^{-1/4})<.041+O(q^{-1/4})\).

Taylor expansion at increment \(-Y'(s)/M_l(s)\) gives
\(|Y'(s)|^2\le2M_l(s)(Y(s)+e_l(s))\), also true when \(M_l(s)=0\).
Indeed the increment has modulus at most one, so the tail costs at
most half \(M_l(s)\) times its square. Apply Cauchy--Schwarz with
\(s=11/5,\ t=-s\) to obtain
\[
 |\mathbb E Y'(s)Y'(t)|^2
 \le 4(.041+O(q^{-1/4}))
       (\mathbb E Y(s)Y(t)+O(q^{-1/4})).
\]
We used \(\|Y\|_\infty\ll q^{1/4}\) and the mean bound on \(e_l\)
to remove the two errors inside the product.
At \(z=2s\), the mixed derivative of the main term in
\eqref{eq:grid-gram} and the value term satisfy
\begin{align*}
 \frac{1+\cos s}4 C(z)+\sin s\,C'(z)+(1-\cos s) C''(z)&<-.0064,\\
 (1-\cos s)C(z)&>.07844.
\end{align*}
For these inequalities use \(.808496<\sin s<.808497\)
and \(-.588502<\cos s<-.588501\), obtained by alternating
Taylor sums through degree twenty and the next term.
Thus \(\mu^2\ge .07844+.0064^2/.164-O(q^{-1/4})\).
Twice the main term exceeds \(.3967^2\), and \(K=\sqrt q\,\mu+1/2\) with \(\mu\ge0\).  Taking square roots
proves the proposition.  Since \(q=2m+1\), this also proves
\Cref{thm:complementary-transfer}.
\end{proof}

\section{The nearest-integer word and arithmetic resonance}
\label{sec:canonical-phase}

The canonical word has a bounded prefix error at each index, so it
is a natural candidate for the discrepancy bound.  Its prefix errors
are samples of a periodic sawtooth along a quadratic sequence.  We
will use this description twice, first for an upper bound on the
circle and then for an exact calculation at a third root of unity.

\subsection{Prefixes and the discrete sawtooth}

Let \(q=2m+1\), and for \(0\le j<q\) put
\[
 \phi_j=\frac{j(j+1)}{2q},\qquad
 b_j=\left\lfloor\phi_j+\frac12\right\rfloor,
 \qquad R_j=\phi_j-b_j.
\]
Since \(0<\phi_j-\phi_{j-1}=j/q<1\), the increments of \(b_j\) are zero
or one.  Thus
\begin{equation}
 u_j=1-(b_j-b_{j-1})\in\{0,1\},
 \qquad d_j=R_j-R_{j-1}
 \label{eq:canonical-definition}
\end{equation}
defines a binary word.  We call it the \emph{canonical nearest-integer
lift}.

\begin{lemma}[Canonical identities]
\label{lem:canonical-identities}
The canonical word is complementary and satisfies
\begin{align}
 \operatorname{tr}(T_u^2)&=\frac{q^2}{24}+O(q),
 \label{eq:canonical-second-moment}\\
 \operatorname{tr}(T_u^3)
 &=-\frac q4
 \sum_{\substack{a,b,c\ge1\\a+b+c=q}}d_ad_bd_c.
 \label{eq:canonical-third-moment}
\end{align}
\end{lemma}

\begin{proof}
No \(\phi_j\) is a half-integer, because \(j(j+1)\) is even whereas
\(q(2r+1)\) is odd.  The identity
\(\phi_{q-1-j}=m-j+\phi_j\) therefore gives
\(R_{q-1-j}=R_j\).  Taking successive differences yields
\(d_{q-k}=-d_k\), hence \(u_{q-k}=1-u_k\).

The Boolean identity for \(b_k-b_{k-1}\) and summation by parts give
\[
 \sum_{k=1}^{q-1}d_k^2
 =\frac{q^2-1}{6q}-\frac2q\sum_{j=1}^{q-2}R_j
 =\frac q6+O(1),
\]
because \(|R_j|<1/2\).  Complementarity then pairs the lags \(k\) and
\(q-k\) in the Toeplitz trace identity and gives
\[
 \operatorname{tr}(T_u^2)
 =\frac q4\sum_{k=1}^{q-1}d_k^2,
\]
which proves \eqref{eq:canonical-second-moment}.

For the cubic trace, expand over triples of distinct indices.  An ordered
gap triple \(a,b,c\ge1\), \(a+b+c=q\), contributes
\(3d_ad_bd_{a+b}/4=-3d_ad_bd_c/4\) and has \(c\) placements.  Symmetry in
\(a,b,c\) replaces \(c\) by \(q/3\), proving
\eqref{eq:canonical-third-moment}.
\end{proof}

\begin{lemma}[Discrete sawtooth expansion]\label{lem:sawtooth}
Write \(\mathrm e(x)=e^{2\pi ix}\),
\(\mathcal H_q=\{-m,\ldots,m\}\), and
\(\psi(x)=x-\lfloor x+1/2\rfloor\).  The exact discrete Fourier expansion
of the centered sawtooth on \(q^{-1}\mathbb Z/\mathbb Z\) is
\begin{equation}
 R_j=\psi(\phi_j)
 =\sum_{\substack{h\in\mathcal H_q\\h\ne0}}
 c_{q,h}\,\mathrm e(h\phi_j),
 \qquad
 c_{q,h}=\frac{(-1)^{h+1}}{2iq\sin(\pi h/q)}.
 \label{eq:canonical-sawtooth-dft}
\end{equation}
Consequently
\begin{equation}
 d_j=\sum_{\substack{h\in\mathcal H_q\\h\ne0}}
 c_{q,h}\,\mathrm e(h\phi_j)
 \bigl(1-\mathrm e(-hj/q)\bigr).
 \label{eq:canonical-harmonic-difference}
\end{equation}
\end{lemma}

\begin{proof}
The centered samples \(r/q\), \(-m\le r\le m\), have mean zero.
For \(h\ne0\) put \(z=\mathrm e(-h/q)\).  Differentiating the
geometric series before specializing at \(z\) gives
\[
 c_{q,h}=\frac1{q^2}\sum_{r=-m}^m rz^r
 =-\frac{z^{-m}}{q(1-z)}
 =\frac{(-1)^{h+1}}{2iq\sin(\pi h/q)}.
\]
Every \(\phi_j\) is a multiple of \(1/q\).  Fourier inversion therefore
gives \eqref{eq:canonical-sawtooth-dft}, and taking a difference with
\(\phi_j-\phi_{j-1}=j/q\) proves \eqref{eq:canonical-harmonic-difference}.
\end{proof}

\subsection{Uniform bounds from incomplete Gauss sums}

\begin{proposition}[Canonical near-square-root upper bound]
\label{prop:canonical-upper}
For the canonical nearest-integer lift, let
\[
 \sigma_{-1/2}(q)=\sum_{r\mid q}r^{-1/2},
 \qquad
 \mathcal T_q=\log(2q)\sigma_{-1/2}(q).
\]
Then
\begin{equation}
 \|D_u\|_\infty\ll\sqrt q\,\mathcal T_q,
 \qquad
 \|T_u\|\ll\sqrt q\,\mathcal T_q
 =q^{1/2+o(1)}.
 \label{eq:canonical-upper}
\end{equation}
\end{proposition}

\begin{proof}
Put
\[
 Q_q(z)=\sum_{j=0}^{q-1}R_jz^j.
\]
The endpoint values \(R_0=R_{q-1}=0\) and summation by parts give
\begin{equation}
 \sum_{k=1}^{q-1}d_kz^k=(1-z)Q_q(z).
 \label{eq:canonical-prefix-factor}
\end{equation}
We first make explicit the
real-linear-phase form of the classical incomplete Gaussian estimate.
For odd \(Q\ge3\), \((a,Q)=1\), and every interval \(I\) of length at
most \(Q\), Oskolkov's equation (1.4)
\cite[pp.~182--184]{Oskolkov} gives
\[
 \left|\sum_{r\in I\cap\Z}\mathrm e(ar^2/Q)\right|\ll\sqrt Q.
\]
His half-weight convention at integral endpoints changes the sum by at
most one.  Given \(\beta\in\R\), choose \(b\in\Z\) with
\(|\beta-b/Q|\le1/(2Q)\) and \(t\in\Z\) with
\(2at\equiv b\pmod Q\).  Completing the square gives
\[
 ar^2+br\equiv a(r+t)^2-at^2\pmod Q.
\]
Thus every interval partial sum with linear phase \(br/Q\) has the same
bound.  Partial summation against \(\mathrm e((\beta-b/Q)r)\) costs at
most \(1+2\pi|\beta-b/Q|\,|I|\le1+\pi\), proving, uniformly in real
\(\beta\),
\[
 \left|\sum_{r\in I\cap\Z}
 \mathrm e\left(\frac{ar^2}{Q}+\beta r\right)\right|
 \ll\sqrt Q.
\]

Insert the exact expansion \eqref{eq:canonical-sawtooth-dft} and put
\[
 G_{h,x}=\sum_{j=0}^{q-1}
 \mathrm e\left(\frac{hj(j+1)}{2q}\right)e^{ijx}.
\]
For \(0<|h|\le(q-1)/2\), let
\(A_h=h(q+1)/2\), \(g=(h,q)=(A_h,q)\), and \(Q=q/g\).
Since \(j(j+1)\) is even,
\[
 \mathrm e\left(\frac{hj(j+1)}{2q}\right)e^{ijx}
 =\mathrm e\left(\frac{(A_h/g)j^2}{Q}
       +\left(\frac{A_h}{q}+\frac{x}{2\pi}\right)j\right).
\]
Here \(Q\ge3\) is odd and \((A_h/g,Q)=1\).  Divide \(0\le j<q\) into
\(g\) consecutive blocks of \(Q\) integers.  The estimate just proved
bounds each block by \(O(\sqrt Q)\), so
\(|G_{h,x}|\ll\sqrt{q(h,q)}\), uniformly on the entire circle.
Since \(|c_{q,h}|\le1/(4|h|)\), the sawtooth expansion gives
\begin{align*}
 \|Q_q\|_\infty
 &\ll\sqrt q\sum_{h=1}^{(q-1)/2}\frac{\sqrt{(h,q)}}h\\
 &\le\sqrt q\log(2q)\sum_{r\mid q}r^{-1/2}
 =\sqrt q\,\mathcal T_q.
\end{align*}
Now \eqref{eq:canonical-prefix-factor} gives
\(\|D_u\|_\infty\le2\|Q_q\|_\infty\), and the Toeplitz moment identity
gives \(\|T_u\|\le\|D_u\|_\infty\).  Finally
\(\sigma_{-1/2}(q)\le\tau(q)=q^{o(1)}\).
\end{proof}

\subsection{Third-root resonance and large character values}

\begin{theorem}[Canonical third-root \(L\)-value resonance]
\label{thm:canonical-lvalue-resonance}
Let \(p\equiv5\pmod{24}\) be prime, put \(q=3p\), and let
\(P_q(z)=\sum_{k=1}^{q-1}d_kz^k\) for the canonical nearest-integer lift.
For a fundamental discriminant \(\Delta\), write
\(\chi_\Delta(n)=\left(\frac{\Delta}{n}\right)\) for the Kronecker
character.  Then, with
\(\zeta_3=e^{2\pi i/3}\),
\begin{equation}
 \frac{|P_q(\zeta_3)|}{\sqrt q}
 =\frac1\pi\left(
 \sqrt{\frac38}L(1,\chi_{-24p})
 +\frac12L(1,\chi_{-4p})
 +\sqrt2L(1,\chi_{-8p})\right)-\frac1{3\sqrt p}.
 \label{eq:canonical-lvalue-identity}
\end{equation}
Moreover,
\begin{equation}
 \frac{\|D_u\|_\infty}{\sqrt q}
 \ge\frac{q}{2(q-1)}\frac{|P_q(\zeta_3)|}{\sqrt q},
 \label{eq:canonical-root-bernstein}
\end{equation}
and, writing \(\gamma\) for Euler's constant,
\begin{equation}
 \limsup_{\substack{p\to\infty\\p\equiv5\ ({\rm mod}\ 24)}}
 \frac{\|D_u\|_\infty}{\sqrt{3p}\log\log(3p)}
 \ge\frac{e^\gamma}{4\sqrt2\,\pi}.
 \label{eq:canonical-loglog-obstruction}
\end{equation}
In particular, the canonical cosine norm is not \(O(\sqrt q)\).
This conclusion does not assert that \(\|T_u\|/\sqrt q\) is unbounded.
\end{theorem}

\begin{proof}
Keep the notation \(R_j\) from \eqref{eq:canonical-definition}, and put
\[
 T_r=\sum_{a=0}^{p-1}R_{3a+r}\qquad(0\le r<3).
\]
The change of variables \(a\mapsto-a-1\) gives \(T_2=T_0\).  Hence
\begin{equation}
 Q_q(\zeta_3)=\zeta_3(T_1-T_0),\qquad
 P_q(\zeta_3)=i\sqrt3\,(T_1-T_0).
 \label{eq:canonical-third-root-groups}
\end{equation}
Let \(\psi(t)=t-\lfloor t+1/2\rfloor\).  Grouping the quadratic phases by
their residue modulo three gives
\[
 T_0=\sum_{a\bmod p}\psi\left(\frac{3a^2+a}{2p}\right),
 \qquad
 T_1=\frac13+
 \sum_{a\bmod p}\psi\left(\frac{3a(a+1)}{2p}\right).
\]
Indeed, the extra displacement \(1/(3p)\) in the second sum crosses no
centered-grid discontinuity and therefore contributes exactly \(1/3\).
Write \(\chi_p=(\mathord\cdot/p)\), \(H=(p-1)/2\), and
\[
 a_0=\frac{5p-1}{24},\qquad a_1=\frac{7p-3}{8}.
\]
Completing the two quadratic squares, applying the exact discrete sawtooth
expansion \eqref{eq:canonical-sawtooth-dft} with modulus \(p\), and using
\(\tau(\chi_p)=\sqrt p\) and \(\chi_p(3/2)=1\), gives
\begin{align}
 \frac{T_0-T_1}{\sqrt p}
 ={}&\sum_{h=1}^{H}
 \frac{(-1)^{h+1}\chi_p(h)}{p\sin(\pi h/p)}
 \left\{\sin\left(\frac{2\pi ha_0}{p}\right)
 -\sin\left(\frac{2\pi ha_1}{p}\right)\right\}
 -\frac1{3\sqrt p}.
 \label{eq:canonical-finite-third-root}
\end{align}

We convert the finite sum without an error term.  Put
\[
 A(n)=\sin\left(\frac{3\pi n}{4}\right)
      -\sin\left(\frac{17\pi n}{12}\right).
\]
For \(0<\alpha<2\pi\) with \(\alpha p/(2\pi)\notin\Z\), put
\(m=\lfloor\alpha p/(2\pi)\rfloor\).  For
\(1\le h<p\), the standard twisted-cosecant partial fraction identity is
\begin{equation}
 \operatorname {PV}\sum_{k\in\mathbb Z}
 \frac{\sin(\alpha(h+kp))}{h+kp}
 =\frac{\pi\sin((2m+1)\pi h/p)}{p\sin(\pi h/p)}.
 \label{eq:twisted-cosecant-completion}
\end{equation}
It follows directly by taking imaginary parts in the partial fraction
expansion of \(\sum_{k\in\mathbb Z}e^{ik\beta}/(k+z)\).
Apply \eqref{eq:twisted-cosecant-completion} at
\(\alpha=3\pi/4,17\pi/12\).  Since \(p\equiv5\pmod{24}\), neither
\(3p/8\) nor \(17p/24\) is an integer, so both applications are
nonresonant.  Grouping the
two-sided series by residues modulo \(p\), then using that \(\chi_p\) is
even and \(A\) is odd, transforms \eqref{eq:canonical-finite-third-root}
exactly into
\begin{equation}
 \frac{T_0-T_1}{\sqrt p}
 =\frac1\pi\sum_{n=1}^\infty\frac{\chi_p(n)A(n)}n
 -\frac1{3\sqrt p}.
 \label{eq:canonical-third-root-dirichlet-series}
\end{equation}

Now \(A(3n)=0\) and \(\chi_p(2)=-1\).  For \((u,6)=1\), a check of the
eight residue classes modulo \(24\), using the period two of
\(A(2^vu)\) in \(v\) for \(v\ge3\), gives the exact identity
\begin{equation}
 \sum_{v=0}^\infty\frac{(-1)^vA(2^vu)}{2^v}
 =\sqrt{\frac38}\chi_{-24}(u)
 +\frac34\chi_{-4}(u)
 +\frac{3}{2\sqrt2}\chi_{-8}(u).
 \label{eq:canonical-third-root-character-table}
\end{equation}
First truncate at \(n\le X\) and group by \(n=2^v u\).
For each fixed \(v\), the function of \(u\) given by
\(\one_{(u,6)=1}\chi_p(u)A(2^vu)\) is periodic modulo \(24p\)
and has mean zero by the Chinese remainder theorem.  Its partial sums
are \(O(p)\) uniformly in \(v\).  Partial summation gives the same
bound with weight \(1/u\), so the additional factor \(2^{-v}\)
allows passage to the limit as \(X\to\infty\).
In the last two terms, excluding multiples of three supplies the Euler
factors \(2/3\) and \(4/3\), respectively, because
\(\chi_p\chi_{-4}(3)=1\) and \(\chi_p\chi_{-8}(3)=-1\).  Thus
\[
 \sum_{n=1}^\infty\frac{\chi_p(n)A(n)}n
 =\sqrt{\frac38}L(1,\chi_{-24p})
  +\frac12L(1,\chi_{-4p})
  +\sqrt2L(1,\chi_{-8p}).
\]
The quadratic class-number formula also identifies, with \(h(\Delta)\) the
class number of discriminant \(\Delta\),
\[
 T_0-T_1=\frac{h(-24p)}8+\frac{h(-4p)}4+\frac{h(-8p)}2-\frac13
 \ge\frac{13}{24}>0.
\]
Together with \eqref{eq:canonical-third-root-groups} and
\eqref{eq:canonical-third-root-dirichlet-series}, this proves
\eqref{eq:canonical-lvalue-identity}.

It remains to produce large values in the required prime class.  We record
the short adaptation of Lamzouri's prime-family argument
\cite[Theorem~2.7 and Lemma~6.2]{Lamzouri}.  Let \(\log_j\) denote the
\(j\)-fold iterated logarithm, take a sufficiently small fixed \(c_1>0\),
and set
\[
 y=\frac{c_1\log x\,\log_4x}{\log_2x\,\log_3x},
 \qquad Y=10y\log y.
\]
In Lamzouri's local-symbol lemma choose the parity class \(p\equiv1\pmod4\)
and prescribe
\[
 \chi_p(2)=\chi_p(3)=-1,\qquad
 \chi_p(\ell)=\chi_{-8}(\ell)\quad(5\le\ell\le y, \ell\text{ prime}).
\]
The first two signs force \(p\equiv5\pmod{24}\), and the lemma supplies
\(\gg\pi(x)\exp(-(3+o(1))y)\) such primes.  Write \(P^+(n)\) for the largest
prime factor of \(n\), with \(P^+(1)=1\), and set \(Z=x^{21/40}\).
Lamzouri's Theorem~2.7 with \(h=\chi_{-8}\), \(A=1\), evaluated at
\(\alpha=0\), bounds the number of primes \(p\le x\) for which
the nonsmooth tail satisfies
\[
 \left|\sum_{\substack{n\le Z\\P^+(n)>Y}}
 \frac{(\frac np)\chi_{-8}(n)}{n}\right|>e^\gamma
\]
by \(\ll\pi(x)\exp(-(5+o(1))y)\). Here we used \(Y/(2\log Y)\sim5y\).
Our choice gives \(Y\le c\log x\,\log_4x/\log_3x\) for sufficiently
small \(c_1\).  Thus we can select \(p\in[\sqrt x,x]\) with the
prescribed signs and tail at most \(e^\gamma\).  For these primes
\((\frac np)=\chi_p(n)\) by quadratic reciprocity.

Truncating \(L(1,\chi_{-8p})\) at \(Z\) costs
\(O(\sqrt p\log p/Z)=o(1)\) by P\'olya--Vinogradov and partial summation.
The smooth part can be extended to infinity.  Indeed for
\(\eta=1/\log Y\),
\[
 \sum_{\substack{n>Z\\P^+(n)\le Y}}\frac1n
 \le Z^{-\eta}\prod_{\ell\le Y}(1-\ell^{-1+\eta})^{-1}=o(1),
\]
since \(\ell^\eta\le e\) and Mertens' estimate bounds the product by
a fixed power of \(\log Y\).  The local symbol at three is \(-1\)
for \(\chi_{-8p}\), and those at the primes from five through \(y\)
are \(+1\).  The Euler product and Mertens' theorem now give
\begin{align*}
 L(1,\chi_{-8p})
 &\ge \frac34
 \prod_{5\le\ell\le y}\left(1-\frac1\ell\right)^{-1}
 \prod_{y<\ell\le Y}\left(1+\frac1\ell\right)^{-1}-O(1)\\
 &=\left(\frac{e^\gamma}{4}-o(1)\right)\log y
  =\left(\frac{e^\gamma}{4}-o(1)\right)\log_2p.
\end{align*}
Here and above products indexed by \(\ell\) run over primes.  This proves
the existence of infinitely many required primes with that lower bound.
All three quadratic \(L\)-values in \eqref{eq:canonical-lvalue-identity}
are positive.  Retaining only the \(\chi_{-8p}\) term therefore gives
\[
 \limsup_{\substack{p\to\infty\\p\equiv5\ ({\rm mod}\ 24)}}
 \frac{|P_{3p}(\zeta_3)|}{\sqrt{3p}\log\log(3p)}
 \ge\frac{e^\gamma}{2\sqrt2\,\pi}.
\]

Finally, complementarity gives \(D_u(2\pi/3)=0\) and, after pairing the
lags \(k\) and \(q-k\),
\[
 D_u'(2\pi/3)=-\frac q2\operatorname {Im}P_q(\zeta_3).
\]
Bernstein's inequality
\(\|D_u'\|_\infty\le(q-1)\|D_u\|_\infty\) proves
\eqref{eq:canonical-root-bernstein}.  Combining it with the preceding
display proves \eqref{eq:canonical-loglog-obstruction}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:resonance-intro}]
The prefix errors in \eqref{eq:canonical-definition} have modulus
strictly less than \(1/2\) by the parity argument in
\Cref{lem:canonical-identities}.  \Cref{prop:canonical-upper} gives
the upper estimate, and \eqref{eq:canonical-loglog-obstruction}
gives the claimed lower bound along prime multiples.
\end{proof}

\section{Quadratic phases in the cubic trace}\label{sec:cubic}

The resonance at a single point explains large absolute values.
To study the most negative eigenvalue, we instead average over the
entire odd half-grid.  The second moment is fixed to leading order
by \Cref{lem:canonical-identities}.  In the third moment the arithmetic
of the word survives the average.

\begin{theorem}[Cubic trace and the least canonical eigenvalue]
\label{thm:canonical-phase}
Let \(s=7/2\), let \(\chi_{-4},\chi_8,\chi_{-8}\) be the primitive real
Dirichlet characters of discriminants \(-4,8,-8\), respectively, and put
\begin{equation}
 \begin{split}
 S_{\mathrm{phase}}
 ={}&\frac{1-2^{-s}}{\sqrt2}\zeta(s)
 +\frac1{16}L(s,\chi_{-4})
 +\frac1{256}\bigl(L(s,\chi_8)+L(s,\chi_{-8})\bigr),\\
 B_{\mathrm{phase}}
 ={}&\frac4{17\pi^4}S_{\mathrm{phase}}
 =0.00192137\ldots.
 \end{split}
 \label{eq:canonical-phase-constant}
\end{equation}
For the canonical nearest-integer lift at odd order, one has the exact
one-sided cubic asymptotic
\begin{equation}
 \limsup_{\substack{q\to\infty\\q\ \mathrm{odd}}}
 \frac{\operatorname{tr}(T_u^3)}{q^{5/2}}
 =B_{\mathrm{phase}},
 \label{eq:canonical-cubic-bound}
\end{equation}
and consequently
\begin{align}
 \liminf_{\substack{q\to\infty\\q\ \mathrm{odd}}}
 \frac{-\lambda_{\min}(T_u)}{\sqrt q}
 &\ge
 \sqrt{144B_{\mathrm{phase}}^2+\frac1{16}}
 -12B_{\mathrm{phase}}\notag\\
 &=0.228004\ldots.
 \label{eq:canonical-eigenvalue-bound}
\end{align}
In particular this explicit family is separated from the universal leading
constant \(1/(2\sqrt2\pi)\).
\end{theorem}

We prove the trace formula in this section and deduce the eigenvalue
bound in \Cref{sec:gram}.  Inserting the sawtooth expansion into the
cubic trace produces quadratic sums on a triangle.  Only the phases
of rank one contribute on the scale \(q^{5/2}\) of the trace.
Their signs matter, so we keep the complex phases until we have
summed over the shapes of the rank-one forms.

\subsection{The harmonic expansion and the nondegenerate phases}

Put
\[
 S_q=\sum_{\substack{a,b,c\ge1\\a+b+c=q}}d_ad_bd_c.
\]
Expanding \eqref{eq:canonical-harmonic-difference} three times gives
\begin{equation}
 S_q=\sum_{\substack{h_1,h_2,h_3\in\mathcal H_q\\h_1h_2h_3\ne0}}
 c_{q,h_1}c_{q,h_2}c_{q,h_3}\,
 \mathcal G_q(h_1,h_2,h_3),
 \label{eq:canonical-harmonic-expansion}
\end{equation}
where
\[
 \mathcal G_q(\boldsymbol h)
 =\sum_{\substack{a,b,c\ge1\\a+b+c=q}}
 \prod_{\nu=1}^3
 \mathrm e(h_\nu\phi_{j_\nu})
 \bigl(1-\mathrm e(-h_\nu j_\nu/q)\bigr),
 \qquad (j_1,j_2,j_3)=(a,b,c).
\]
After substituting \(c=q-a-b\), the determinant of the Hessian
of the phase is \(\Delta(\boldsymbol h)/q^2\), where
\begin{equation}
 \Delta(\boldsymbol h)=h_1h_2+h_1h_3+h_2h_3.
 \label{eq:canonical-hessian}
\end{equation}

\begin{lemma}[Nondegenerate phases]\label{lem:nondegenerate}
The part of \eqref{eq:canonical-harmonic-expansion} with
\(\Delta(\boldsymbol h)\ne0\) is
\begin{equation}
 O(q^{1+o(1)})=o(q^{3/2}).
 \label{eq:canonical-full-rank-small}
\end{equation}
\end{lemma}

\begin{proof}
For
\[
 \Omega_q=\{(a,b):0\le a,b\le q-1,\ a+b\le q-1\}
 \subset(\mathbb Z/q\mathbb Z)^2,
\]
we may first add the axes \(a=0\) and \(b=0\) to the triangular
sum, since the product of the difference factors vanishes there.
Only then do we expand the eight terms.  With the unnormalized Fourier
transform, direct geometric summation gives
\(\|\widehat{\one_{\Omega_q}}\|_1\ll q^2\log(2q)\).  Fourier completion
therefore bounds each of the eight incomplete quadratic sums arising from
the difference factors by \(O(\log q)\) times the largest complete sum.
For
\[
 M(\boldsymbol h)=
 \begin{pmatrix}h_1+h_3&h_3\\h_3&h_2+h_3\end{pmatrix},
\]
write \(G_M(\ell)\) for the complete sum over
\(x\in(\Z/q\Z)^2\) of
\(\mathrm e((\bar2 x^{\mathsf T} Mx+\ell^{\mathsf T}x)/q)\),
where \(2\bar2\equiv1\pmod q\).  In the squared modulus, summing over
\(x\) after fixing the difference of the two arguments leaves only
differences in the kernel of \(M\).  Thus
\begin{equation}
 |G_M(\ell)|\le q\sqrt{|\ker(M\bmod q)|}.
 \label{eq:canonical-gauss-kernel}
\end{equation}
If \(g=(h_1,h_2,h_3)\), the Smith invariants are
\(g\) and \(|\Delta|/g\).

For completeness, the weighted determinant estimate used to sum these
kernels is
\begin{equation}
 \sum_{\substack{0<|x|,|y|,|z|\le Q\\
 xy+xz+yz\ne0\\r\mid xy+xz+yz}}
 \frac1{|xyz|}\ll_\varepsilon\frac{Q^\varepsilon}{r}.
 \label{eq:canonical-weighted-congruence}
\end{equation}
To see this, decompose dyadically, assume \(X\le Y\le Z\), and write
\(xy+xz+yz=kr\).  There are \(O(YZ/r)\) possible nonzero values of \(k\).
For fixed \(x,k\), the factorization
\((x+y)(x+z)=x^2+kr\) leaves only \(Q^\varepsilon\) divisor choices.  Thus
the box contains \(O_\varepsilon(XYZQ^\varepsilon/r)\) triples, which gives
the required reciprocal-weight bound after division by \(XYZ\).
If \(x^2+kr=0\), then \(y=-x\) or \(z=-x\).  Put
\[
 s(r)=\prod_p p^{\lceil v_p(r)/2\rceil}.
\]
The condition \(r\mid x^2\) is equivalent to \(s(r)\mid x\), and
\(s(r)^2\ge r\).  Its reciprocal mass is therefore \(O(r^{-1})\), up to the
same dyadic logarithms.  This proves
\eqref{eq:canonical-weighted-congruence}.

To apply it, write \(h_j=gk_j\) and
\(Q=\lfloor q/(2g)\rfloor\).  The coefficient-weighted square root of the
kernel in \eqref{eq:canonical-gauss-kernel} is at most a constant times
\[
 \frac{g^{-2}\sqrt{\gcd(\Delta(\boldsymbol k),q)}}
 {|k_1k_2k_3|}.
\]
Use
\[
 \sqrt{\gcd(n,q)}
 \le\sum_{\substack{r\mid q\\r\mid n}}\sqrt r
\]
and \eqref{eq:canonical-weighted-congruence}.  The sums
\(\sum_g g^{-2}\) and \(\sum_{r\mid q}r^{-1/2}=q^{o(1)}\) converge or grow
subpolynomially.  The cases \(Q<2\) contribute only \(O(q^{-1})\) before
completion.  Since \(|c_{q,h}|\le1/(4|h|)\), the total bound is
\(O_\varepsilon(q^{1+\varepsilon})\) for every \(\varepsilon>0\).
\end{proof}

\subsection{Classification and evaluation of the rank-one phases}

\begin{lemma}[Rank-one triples]\label{lem:rank-one-triples}
For nonzero \(h_1,h_2,h_3\) the solutions of \(\Delta=0\) have,
up to a global sign and the choice of exceptional coordinate, the
unique parametrization
\begin{equation}
 h_1=dA(A+B),\qquad h_2=dB(A+B),\qquad h_3=-dAB,
 \label{eq:canonical-rank-one}
\end{equation}
where \(d,A,B\ge1\) and \((A,B)=1\).
\end{lemma}

\begin{proof}
The three signs cannot all agree.  Choose the sign and ordering so that
\(h_1,h_2>0\) and \(h_3<0\), retaining the order of the positive pair.
Write \(h_1=gA\), \(h_2=gB\) with \((A,B)=1\).  Then
\(h_3=-gAB/(A+B)\).  As \((AB,A+B)=1\), we have \(g=d(A+B)\).
This determines the parameters uniquely and the converse follows by
substitution.
\end{proof}

The quadratic part for this ordering is a multiple of
\((Aa-Bb)^2\).  We can therefore integrate in the transverse
direction and apply one-dimensional Poisson summation in \(Aa-Bb\).

\begin{lemma}[Evaluation of a rank-one phase]\label{lem:rank-one-phase}
For the ordered triple \eqref{eq:canonical-rank-one}, uniformly for
\(\max_i|h_i|\) bounded by a fixed power of \(\log q\), we have
\begin{equation}
 \mathcal G_q(h_1,h_2,h_3)
 =-\frac{32i\,\mathrm e(1/8)}{3\pi d^{3/2}AB(A+B)}
 q^{3/2}\mathcal K_q(d,A,B)+O(qP(d,A,B)),
 \label{eq:canonical-rank-one-asymptotic}
\end{equation}
where \(P\) is a fixed polynomial and
\begin{align}
 \mathcal K_q(d,A,B)
 ={}&\sum_{\substack{0\le n<dA\\B(dA-n)\ \mathrm{odd}}}
 (-1)^{An}\mathrm e\left(-\frac{qn^2}{2d}\right)\notag\\
 &+\sum_{\substack{1\le m<dB\\A(dB-m)\ \mathrm{odd}}}
 (-1)^{Bm}\mathrm e\left(-\frac{qm^2}{2d}\right).
 \label{eq:canonical-alias-sum}
\end{align}
In particular,
\begin{equation}
 |\mathcal K_q(d,A,B)|\le\frac{d(A+B)}2.
 \label{eq:canonical-alias-count}
\end{equation}
\end{lemma}

\begin{proof}
Put \(\kappa=dAB(A+B)\), and set
\[
 \mathcal R=Aa-Bb,\qquad L=a+b,\qquad
 \rho=\frac{\mathcal R}{q},\qquad v=\frac{L}{q(A+B)}.
\]
The inverse coordinates are
\[
 a=\frac{\mathcal R+BL}{A+B},\qquad
 b=\frac{AL-\mathcal R}{A+B}.
\]
For fixed \(\mathcal R\), integrality selects one residue class of \(L\)
modulo \(A+B\).  Hence \(v\) runs through a shifted mesh of spacing \(1/q\)
on
\begin{equation}
 v_-(\rho):=\max\left\{-\frac{\rho}{B(A+B)},
 \frac{\rho}{A(A+B)},0\right\}
 \le v\le\frac1{A+B}.
 \label{eq:canonical-mesh-interval}
\end{equation}
Modulo integers, the phase and the three difference factors become
\begin{equation}
 \mathrm e\left(\frac{d\mathcal R^2}{2q}
 +\frac{d(A-B)\mathcal R}{2q}+\frac{3\kappa v}{2}\right)
 \label{eq:canonical-mesh-phase}
\end{equation}
and
\begin{equation}
 \bigl(1-\mathrm e(-\kappa v-dA\rho)\bigr)
 \bigl(1-\mathrm e(-\kappa v+dB\rho)\bigr)
 \bigl(1-\mathrm e(-\kappa v)\bigr).
 \label{eq:canonical-mesh-amplitude}
\end{equation}
Let \(H_\rho(v)\) be the product of \(\mathrm e(3\kappa v/2)\) with
\eqref{eq:canonical-mesh-amplitude}, and set
\[
 J(\rho)=\int_{v_-(\rho)}^{1/(A+B)}H_\rho(v)\,dv,
 \qquad
 F(\rho)=\one_{[-B,A]}(\rho)
 \mathrm e\left(\frac{d(A-B)\rho}{2}\right)J(\rho).
\]
Each difference factor vanishes on one side of the triangle and
all three vanish at every vertex.  At the breakpoints \(-B,0,A\)
the two smooth descriptions of the integral differ by an integral
over a segment of length \(O(|\rho-\rho_0|)\) at a vertex.  Its
integrand vanishes to third order there, so the difference vanishes
to fourth order.  Thus the zero extension of \(F\) is \(C^3\)
and piecewise smooth, with derivatives through order four on each
piece bounded by a fixed polynomial in \(d,A,B\).  In the estimates
below \(P\) may increase from line to line.  Summing the shifted-mesh
Riemann error over \(O(q(A+B))\) possible values of \(\mathcal R\)
gives
\begin{equation}
 \mathcal G_q(h_1,h_2,h_3)
 =q\sum_{\mathcal R\in\mathbb Z}
 F(\mathcal R/q)\mathrm e\left(\frac{d\mathcal R^2}{2q}\right)
 +O(qP(d,A,B)).
 \label{eq:canonical-one-dimensional-reduction}
\end{equation}

Poisson summation, with its exact scaling, gives
\begin{align}
 \sum_{\mathcal R\in\mathbb Z}
 F(\mathcal R/q)\mathrm e\left(\frac{d\mathcal R^2}{2q}\right)
 &=q\sum_{n\in\mathbb Z}I_n,\notag\\
 I_n&=\mathrm e\left(-\frac{qn^2}{2d}\right)
 \int_{\mathbb R}F(\rho)
 \mathrm e\left(\frac{qd}{2}(\rho-n/d)^2\right)d\rho.
 \label{eq:canonical-one-dimensional-poisson}
\end{align}
For \(-dB<n<dA\), one-dimensional quadratic stationary phase yields
\begin{equation}
 I_n=\mathrm e\left(-\frac{qn^2}{2d}\right)
 \left\{\frac{\mathrm e(1/8)}{\sqrt{qd}}F(n/d)
 +O\left(\frac{P(d,A,B)}q\right)\right\}.
 \label{eq:canonical-stationary-phase}
\end{equation}
For example, Fourier inversion of \(F\) and the quadratic Fresnel
integral give the leading term with \(F(n/d)\) replaced by
\[
 \int_{\R}\widehat F(\xi)\,\mathrm e(n\xi/d)
       \mathrm e(-\xi^2/(2qd))\,d\xi,\qquad
 \widehat F(\xi)=\int_{\R}F(\rho)\,\mathrm e(-\xi\rho)\,d\rho.
\]
The Fresnel identity follows by inserting Gaussian damping and
passing to the limit.  Four integrations by parts give
\(\int_{\R}(1+\xi^2)|\widehat F(\xi)|\,d\xi\ll P(d,A,B)\).
Removing the last exponential costs \(O(P(d,A,B)/(qd))\) inside
this integral.  This also handles the two endpoints, where the main
term vanishes. Outside the closed range, two integrations by parts give
\[
 |I_n|\ll\frac{P(d,A,B)}{q^2\operatorname{dist}(n,[-dB,dA])^2}.
\]
This bound is summable in \(n\).

At a nonnegative alias, the lower endpoint in
\eqref{eq:canonical-mesh-interval} becomes
\(n/[dA(A+B)]\).  At \(n=-m<0\), it becomes
\(m/[dB(A+B)]\).  In either case all three factors in
\eqref{eq:canonical-mesh-amplitude} reduce to \(1-\mathrm e(-\kappa v)\), so
\[
 J(n/d)=-8i\int_{v_-(n/d)}^{1/(A+B)}\sin^3(\pi \kappa v)\,dv.
\]
After the substitution \(t=\kappa v\), the endpoints are \(Bn,dAB\) for
\(n\ge0\), and \(Am,dAB\) for \(n=-m<0\).  Thus
\(\int_j^{j+1}\sin^3(\pi t)\,dt=4(-1)^j/(3\pi)\), together with the
residual factor \(\mathrm e(n(A-B)/2)\), gives precisely
\eqref{eq:canonical-rank-one-asymptotic}--\eqref{eq:canonical-alias-sum}.
Counting the surviving indices of the indicated parities gives
\eqref{eq:canonical-alias-count}.  When \(A,B\) are odd the two
counts add to \(d(A+B)/2\), and in the mixed cases only the range
associated with the even parameter contributes.
\end{proof}

\subsection{The shape sum and uniform truncation}

For fixed harmonics, write
\(c_h=(-1)^{h+1}/(2\pi ih)=\lim_{q\to\infty}c_{q,h}\).
For the orientation in \eqref{eq:canonical-rank-one} we have
\begin{equation}
 c_{h_1}c_{h_2}c_{h_3}
 =\frac{i(-1)^d}{8\pi^3d^3A^2B^2(A+B)^2}.
 \label{eq:canonical-rank-one-coefficient}
\end{equation}
Changing all three signs conjugates this product.
We now sum the phase before taking absolute values. Define
\begin{equation}
 J_d(q)=
 \sum_{\substack{0\le r<2d\\r\equiv d-1\pmod2}}
 (-1)^r\mathrm e\left(-\frac{qr^2}{2d}\right),
 \qquad
 p_d(q)=\operatorname{Re}\left((-1)^de^{\pi i/4}J_d(q)\right).
 \label{eq:canonical-Jd}
\end{equation}

\begin{lemma}[Summation over primitive shapes]\label{lem:shape-sum}
The phase factor satisfies
\[
 \mathcal K_q(d,A,B)=
 \begin{cases}
  (A+B)J_d(q)/2,&A,B\ \text{odd},\\
  -AJ_d(q)/2,&A\ \text{even},\ B\ \text{odd},\\
  -BJ_d(q)/2,&A\ \text{odd},\ B\ \text{even}.
 \end{cases}
\]
The associated sum over coprime shapes is
\begin{equation}
 \frac12
 \sum_{\substack{A,B\ge1\\(A,B)=1\\A,B\ \mathrm{odd}}}
 \frac1{A^3B^3(A+B)^2}
 -\sum_{\substack{A,B\ge1\\(A,B)=1\\A\ \mathrm{even},\ B\ \mathrm{odd}}}
 \frac1{A^2B^3(A+B)^3}
 =\frac2{17}.
 \label{eq:canonical-shape-sum}
\end{equation}
\end{lemma}

\begin{proof}
Split the sums in \eqref{eq:canonical-alias-sum} into blocks modulo
\(2d\).  For \(A,B\) odd, reflect the second interval about zero.
The two ranges join into \(d(A+B)\) consecutive integers after
including the zero-weight endpoint \(-dB\).  Each block contributes
\(J_d(q)\).  In a mixed-parity case only one range survives and it
contains a whole number of blocks of odd residues.  Each contributes
\(-J_d(q)\), by definition for even \(d\) and by shifting the residue
by \(d\) for odd \(d\).

To evaluate \eqref{eq:canonical-shape-sum}, remove the coprimality
condition, and call the resulting left-hand side \(U\).  For nonzero
integers \(x+y+z=0\), put
\[
 \mathcal W(x,y,z)=\frac14
 \frac{(-1)^xx+(-1)^yy+(-1)^zz}{x^3y^3z^3}.
\]
In the chamber \(x=A>0\), \(y=B>0\), \(z=-A-B\), this equals the
odd--odd summand in \eqref{eq:canonical-shape-sum}, the appropriate
half of either mixed-parity summand, or zero when \(A,B\) are both even.
The function is symmetric and invariant under a global sign change.  Thus,
by symmetry among the three coordinates,
\[
 6U=\frac34
 \sum_{\substack{x,y,z\ne0\\x+y+z=0}}
 \frac{(-1)^x}{x^2y^3z^3}.
\]
For \(F_k(t)=\sum_{n\ne0}e^{2\pi int}/n^k
=-(2\pi i)^kB_k(\{t\})/k!\), Fourier orthogonality turns the last sum
into
\[
 \int_0^1F_2(t+1/2)F_3(t)^2\,dt
 =-\frac{32\pi^8}{9}
 \int_0^1B_2(\{t+1/2\})B_3(t)^2\,dt.
\]
Using \(B_2(t)=t^2-t+1/6\) and
\(B_3(t)=t^3-3t^2/2+t/2\), the two integrals on
\([0,1/2]\) and \([1/2,1]\) are each \(-1/71680\).  Consequently
\[
 U=\frac{\pi^8}{80640}=\frac{15}{128}\zeta(8).
\]
Every nonzero common divisor in this parity-supported sum is odd, and the
weight is homogeneous of degree \(-8\).  Hence
\(U=(1-2^{-8})\zeta(8)\) times the left-hand side of
\eqref{eq:canonical-shape-sum}, which proves that identity.

\end{proof}

\begin{lemma}[Uniform truncation of the cubic trace]\label{lem:uniform-truncation}
Along odd integers \(q\) one has the absolutely convergent expansion
\begin{equation}
 \frac{\operatorname{tr}(T_u^3)}{q^{5/2}}
 =-\frac4{17\pi^4}
 \sum_{d\ge1}\frac{p_d(q)}{d^{9/2}}+o(1).
 \label{eq:canonical-rank-one-series}
\end{equation}
\end{lemma}

\begin{proof}
First restrict to height \(\max_i|h_i|\le L=(\log q)^2\).
On this range the approximation in \Cref{lem:rank-one-phase} and
\[
 c_{q,h}=\frac{(-1)^{h+1}}{2\pi ih}
 \left(1+O(h^2/q^2)\right)
\]
have aggregate error \(q\operatorname{polylog}(q)=o(q^{3/2})\).  Above
height \(L\), completion and \eqref{eq:canonical-gauss-kernel} give
\(|\mathcal G_q|\ll q^{3/2}\sqrt d\log(2q)\).  Here the Smith invariants are
\(d,0\).  By symmetry we may bound the coefficient tail for \(A\ge B\)
and double the estimate.  In this range
\[
 \sum_{dA(A+B)>L}
 \frac1{d^{5/2}A^2B^2(A+B)^2}
 \ll L^{-3/2}\log(2L).
\]
Indeed, sum \(B^{-2}\) first.  For \(A\le\sqrt L\) the condition
forces \(d>L/(2A^2)\), leaving \(O(L^{-3/2}/A)\) after summing
\(d^{-5/2}A^{-4}\).  For \(A>\sqrt L\), summing all \(d\) costs
\(O(L^{-3/2})\) in total.  Multiplication by \(\log(2q)\) still gives
\(o(1)\).  We can also extend the limiting main terms to all heights
by \eqref{eq:canonical-alias-count}, which gives an absolutely summable
majorant independent of \(q\).

Pair the two global signs in \eqref{eq:canonical-rank-one}.  The three
choices of the exceptional coordinate, the two conjugate terms and
the factor \(-1/4\) in the normalized trace multiply the coefficient
\(4/(3\pi^4)\) from \eqref{eq:canonical-rank-one-coefficient} and
\eqref{eq:canonical-rank-one-asymptotic} by \(-3/2\).
\Cref{lem:shape-sum} supplies the remaining factor \(2/17\), giving
\eqref{eq:canonical-rank-one-series} after \Cref{lem:nondegenerate}.
The bound \(|p_d(q)|\le d\) also shows absolute convergence directly.
\end{proof}

\subsection{Optimization over odd moduli}

For a given odd part of \(d\), only three powers of two contribute.
The phase of the odd Gauss sum is particularly useful here.

\begin{lemma}[Arithmetic optimization]\label{lem:arithmetic-optimization}
With the notation of \eqref{eq:canonical-Jd},
\[
 \limsup_{\substack{q\to\infty\\ q\ \mathrm{odd}}}
 \left(-\sum_{d\ge1}\frac{p_d(q)}{d^{9/2}}\right)=S_{\mathrm{phase}}.
\]
\end{lemma}

\begin{proof}
Write \(d=2^a b\), where \(b\) is
odd, and put \(g=(q,b)\).  Standard one-dimensional Gauss summation applied
to \eqref{eq:canonical-Jd} gives
\begin{align*}
 |J_b(q)|&=\sqrt{bg},&
 |J_{2b}(q)|&=2\sqrt{bg},&
 |J_{4b}(q)|&=4\sqrt{bg},&
 J_{2^a b}(q)&=0\quad(a\ge3).
\end{align*}
For completeness, put \(b'=b/g\), \(q'=q/g\), and
\[
 G_n(c)=\sum_{r\bmod n}\mathrm e(cr^2/n).
\]
If \(\bar b_\nu b\equiv1\pmod\nu\) for \(\nu=4,8\), and
\(4\bar4\equiv8\bar8\equiv1\pmod{b'}\), the Chinese remainder theorem gives
\begin{align*}
 J_b(q)&=gG_{b'}(-2q'),\\
 J_{2b}(q)&=-2\mathrm e(-q\bar b_4/4)gG_{b'}(-q'\bar4),\\
 J_{4b}(q)&=-4\mathrm e(-q\bar b_8/8)gG_{b'}(-q'\bar8).
\end{align*}
The odd-modulus Gauss sum formula
\(G_n(c)=(\frac cn)\epsilon_n\sqrt n\) for \((c,n)=1\), with
\(\epsilon_n=1\) or \(i\) according as \(n\equiv1\) or \(3\pmod4\),
proves the three displayed magnitudes and puts the first two sums on
coordinate axes.
Consequently the projections defining \(p_b(q)\) and \(p_{2b}(q)\) gain a factor
\(1/\sqrt2\).  For \(8\mid d\), translation by \(d/2\) preserves the odd residues
and reverses the sign of the summand, proving vanishing.

Group the series by its odd part \(b\).  If \(b\nmid q\), then
\(g/b\le1/3\), and the absolute value of that group is at most
\[
 b^{-7/2}\frac1{\sqrt3}
 \left(\frac1{\sqrt2}+\frac1{16}+\frac1{128}\right)
 <b^{-7/2}
 \left(\frac1{\sqrt2}-\frac1{16}-\frac1{128}\right).
\]
For \(\eta\in\{1,3,5,7\}\), let \(q_\eta^*\) denote the compatible
profinite residue that is zero in every odd component and is congruent to
\(\eta\pmod8\).  If \(b\mid q\), the \(b\)-group agrees with the same group
at \(q_{q\bmod8}^*\).  If \(b\nmid q\), the preceding strict inequality
shows that its value is larger than the corresponding group at
\(q_{q\bmod8}^*\), whose value is at most
\(-b^{-7/2}(1/\sqrt2-1/16-1/128)\).  Thus the whole series is minimized at
one of the four \(q_\eta^*\).

At such a residue put \(t\equiv\eta b^{-1}\equiv\eta b\pmod8\).  Directly
from \eqref{eq:canonical-Jd},
\[
 J_b=b,\qquad J_{2b}=-2b(-i)^t,\qquad
 J_{4b}=-4b e^{-\pi it/4}.
\]
Hence the negative of the group sum, multiplied by \(b^{7/2}\),
equals \(1/\sqrt2\) plus the following residue correction.
\[
 \begin{array}{c|rrrr}
 t\bmod8&1&3&5&7\\ \hline
 \text{correction multiplied by }128&9&-8&7&-8
 \end{array}
\]
The four residue-class sums show that the unique minimizing choice is
\(\eta=1\).  Explicitly, if
\(Z_r=\sum_{n\ge1,\ n\equiv r\,(8)}n^{-7/2}\), the comparison with
\(\eta=3,5,7\) reduces respectively to positive multiples of
\(Z_1-Z_3\) and \(Z_5-Z_7\), of \(Z_1-Z_5\), and of
\(17(Z_1-Z_7)-15(Z_3-Z_5)\).  These are positive term by term, using
monotonicity and convexity of \(x^{-7/2}\) in the last case.  Expanding
the resulting residue weights into the three real characters gives
\[
 -\sum_{d\ge1}\frac{p_d(q_1^*)}{d^{9/2}}
 =S_{\mathrm{phase}}.
\]
Finally, by the Chinese remainder theorem there are odd integers \(q_H\)
with \(q_H\equiv1\pmod8\) and divisible by every odd \(b\le H\).
For each finite collection of odd parts the corresponding groups agree
with those at \(q_1^*\) for all sufficiently large \(H\).
Uniform absolute convergence then gives the claimed limsup.
\end{proof}

\section{From moments to the canonical cosine minimum}\label{sec:gram}

The cubic trace controls the lower end of the spectrum through an
elementary inequality.  We first record the scalar form, then improve
it by retaining the frequency of each eigenvalue.

\begin{lemma}[Cubic spectral moment]
\label{lem:cubic-spectral-moment}
Let \(T\ne0\) be a real symmetric trace-zero matrix of order \(q\), put
\(\gamma=-\lambda_{\min}(T)\), and write
\(M_r=q^{-1}\operatorname{tr}(T^r)\).  Then
\begin{equation}
 \gamma\ge
 \frac{\sqrt{M_3^2+4M_2^3}-M_3}{2M_2}.
 \label{eq:cubic-spectral-moment}
\end{equation}
\end{lemma}

\begin{proof}
Every eigenvalue \(\lambda\) satisfies
\((\lambda+\gamma)(\lambda-x)^2\ge0\).  Summing and choosing
\(x=M_2/\gamma\) gives
\(M_2\gamma^2+M_3\gamma-M_2^2\ge0\).  The positive root is
\eqref{eq:cubic-spectral-moment}.
\end{proof}

The extra information we need is an adjacent correlation of the
coefficient errors.  It gives a mixed moment with the first cosine
mode on the half-grid.

\begin{lemma}[Canonical adjacent-mode correlation]
\label{lem:canonical-adjacent-mode}
For the canonical lift, put
\[
 \delta_k=b_k-b_{k-1},\qquad
 h_1=\sum_{k=1}^{q-2}d_kd_{k+1}.
\]
Then
\begin{equation}
 h_1=-\frac q{12}+\frac1{12q}+R_m+R_{m+1}
 -\frac2q\sum_{j=1}^{q-2}R_j
 =-\frac q{12}+O(1).
 \label{eq:canonical-adjacent-correlation}
\end{equation}
\end{lemma}

\begin{proof}
Since \(d_k=k/q-\delta_k\), direct expansion gives
\begin{equation}
 h_1=\frac1{q^2}\sum_{k=1}^{q-2}k(k+1)
 -\frac1q\sum_{k=1}^{q-2}
 \bigl(k\delta_{k+1}+(k+1)\delta_k\bigr)
 +\sum_{k=1}^{q-2}\delta_k\delta_{k+1}.
 \label{eq:canonical-adjacent-expand}
\end{equation}
Let \(W=\sum_{k=1}^{q-1}k\delta_k\).  Summation by parts, using
\(R_0=R_{q-1}=0\), gives
\[
 W=\frac{(q-1)(2q-1)}6+\sum_{j=1}^{q-2}R_j.
\]
Complementarity gives \(\delta_{q-k}=1-\delta_k\), while \(\delta_1=0\).
Thus \(\delta_{q-1}=1\) and \(\sum_k\delta_k=b_{q-1}=m\), from which the
middle sum in \eqref{eq:canonical-adjacent-expand} is \(2W-q\).

For \(1\le k<m\), two consecutive increments cannot both equal one because
\(\phi_{k+1}-\phi_{k-1}=(2k+1)/q<1\), whereas nearest integers
separated by two require their arguments to be more than one apart.
Pairing the adjacent products about the midpoint therefore yields
\[
 \sum_{k=1}^{q-2}\delta_k\delta_{k+1}
 =\sum_{k=1}^{m-1}(1-\delta_k)(1-\delta_{k+1})
 =m-b_m-b_{m+1}.
\]
Substitute these formulas and
\(b_j=\phi_j-R_j\) into
\eqref{eq:canonical-adjacent-expand}.  The polynomial terms reduce to
\(-q/12+1/(12q)\), proving \eqref{eq:canonical-adjacent-correlation}.
\end{proof}

\begin{lemma}[A Gram bound with the first cosine mode]\label{lem:gram}
For the canonical word, suppose that
\(\limsup_{q\to\infty,\ q\ \mathrm{odd}}q^{-5/2}
\operatorname{tr}(T_u^3)\le B\).  Then
\[
 \liminf_{\substack{q\to\infty\\q\ \mathrm{odd}}}
 \frac{-\lambda_{\min}(T_u)}{\sqrt q}
 \ge \sqrt{144B^2+1/16}-12B.
\]
\end{lemma}

\begin{proof}
Use the odd half-grid \(x_j\) from \eqref{eq:odd-half-grid} and put
\[
 z_j=e^{ix_j},\qquad
 \xi_j=\frac1{2\sqrt q}\sum_{k=1}^{q-1}d_kz_j^k,
 \qquad C_j=\cos x_j,
\]
and let \(\E_q\) denote the average over \(0\le j<q\).  By
complementarity the \(\xi_j\) are real, and the antiperiodic Fourier basis
shows that they are the eigenvalues of \(X=T_u/\sqrt q\).  The root filter
\[
 \E_q z_j^n=
 \begin{cases}
  (-1)^{n/q},&q\mid n,\\
  0,&q\nmid n
 \end{cases}
\]
and \Cref{lem:canonical-identities,lem:canonical-adjacent-mode} give
\begin{align}
 \E_q\xi_j&=0,&
 \E_q\xi_j^2&=\frac1{4q}\sum_{k=1}^{q-1}d_k^2
                 =\frac1{24}+O(q^{-1}),\notag\\
 \E_q\xi_j^3&=\frac{\operatorname{tr}(T_u^3)}{q^{5/2}},&
 \E_q(\xi_jC_j)&=\frac{d_1}{2\sqrt q},\notag\\
 \E_q(\xi_jC_j^2)&=\frac{d_2}{4\sqrt q},&
 \E_q(\xi_j^2C_j)&=\frac{h_1}{4q}
                       =-\frac1{48}+O(q^{-1}).
 \label{eq:canonical-joint-moments}
\end{align}
Also \(\E_qC_j=0\) and \(\E_qC_j^2=1/2\).

Set \(c_q=-\lambda_{\min}(T_u)/\sqrt q=-\min_j\xi_j\).  For all real
\(a,t\), the pointwise nonnegativity of
\((\xi_j+c_q)(\xi_j+a+tC_j)^2\) gives the Gram inequality
\begin{align}
0\le{}&\E_q\bigl[(\xi_j+c_q)(\xi_j+a+tC_j)^2\bigr]\notag\\
={}&\E_q\xi_j^3+(2a+c_q)\E_q\xi_j^2+2t\E_q(\xi_j^2C_j)
 +2t(a+c_q)\E_q(\xi_jC_j)\notag\\
&\quad+t^2\E_q(\xi_jC_j^2)+c_q\left(a^2+\frac{t^2}{2}\right).
 \label{eq:canonical-phase-gram}
\end{align}
Let \(L=\liminf c_q\).  The universal lower bound gives \(L>0\).  If
\(L=\infty\) there is nothing to prove.  Otherwise choose a subsequence on
which \(c_q\to L\), fix
\[
 a=-\frac1{24L},\qquad t=\frac1{24L},
\]
and use the assumed bound together with
\eqref{eq:canonical-joint-moments} in
\eqref{eq:canonical-phase-gram}.  Since
\(\limsup\E_q\xi_j^3\le B\), passage to the limit gives
\[
 0\le B+\frac L{24}-\frac1{384L}.
\]
Thus
\(L^2+24BL-1/16\ge0\), and taking the positive root proves the lemma.
\end{proof}

\begin{proof}[Proof of \Cref{thm:canonical-phase}]
The series in \Cref{lem:uniform-truncation} and the optimization in
\Cref{lem:arithmetic-optimization} give \eqref{eq:canonical-cubic-bound}.
Applying \Cref{lem:gram} with \(B=B_{\mathrm{phase}}\) gives
\eqref{eq:canonical-eigenvalue-bound}.  The extra mode improves the
constant from \Cref{lem:cubic-spectral-moment}, which already
separates this family from the universal lower constant.
\end{proof}

\subsection{Return to the cosine minimum}

\begin{corollary}[Canonical Chowla constant]
\label{cor:canonical-chowla}
For the canonical lift, put
\[
 \alpha_q=-\lambda_{\min}(T_u),\qquad
 K_q=-\min_xf_{A_u}(x).
\]
Then
\begin{equation}
 K_q\ge2\alpha_q+\frac12-O\left(\frac{\mathcal T_q^2}{q}\right),
 \label{eq:canonical-near-exact-transfer}
\end{equation}
and, writing \(c_*=\sqrt{144B_{\mathrm{phase}}^2+1/16}-12B_{\mathrm{phase}}\),
\begin{align}
 \liminf_{\substack{q\to\infty\\q\ \mathrm{odd}}}
 \frac{K_q}{\sqrt q}
 &\ge 2c_*=0.456009\ldots, \label{eq:canonical-chowla-q}\\
 \liminf_{\substack{q\to\infty\\q\ \mathrm{odd}}}
 \frac{K_q}{\sqrt{|A_u|}}
 &\ge 2\sqrt2\,c_*=0.644894\ldots. \label{eq:canonical-chowla-cardinality}
\end{align}
\end{corollary}

\begin{proof}
Apply the prefix-sensitive bridge
\eqref{eq:complementary-prefix-bridge} with
\(H_u\le\|Q_q\|_\infty\).  The lower bound
\(\alpha_q\gg\sqrt q\) and \Cref{prop:canonical-upper} make its correction
term \(O(\mathcal T_q^2/q)=q^{-1+o(1)}\).  Now use
\eqref{eq:canonical-eigenvalue-bound} and
\(|A_u|=(q-1)/2\).
\end{proof}

\section{Conclusions and open questions}\label{sec:scope}

The two natural measures of accuracy for a binary rounding can be
far apart.  The nearest-integer word controls every prefix as tightly
as possible, yet its uniform cosine error exceeds every fixed multiple
of \(\sqrt q\) along a subsequence.  Other words attain the square-root
order even under the same complementary symmetry.

Define
\[
 \mathcal E_q^T=\min_{u\in\{0,1\}^{q-1}}\bigl(-\lmin(T_u)\bigr),
 \qquad
 \mathcal E_q^D=\min_{u\in\{0,1\}^{q-1}}
 \bigl(-\min_xD_u(x)\bigr).
\]
\Cref{thm:sqrt-intro,thm:matching-upper} give
\[
 \mathcal E_q^T=\Theta(\sqrt q),\qquad
 \mathcal E_q^D=\Theta(\sqrt q),
\]
and the same statements hold under exact balance, or under complementarity,
when \(q\) is odd.  Thus \(1/2\) is the optimal uniform exponent for this
model.  This does not identify the optimal leading constants, prove
convergence of either normalized extremum, or classify extremizing words.

\begin{remark}[What remains sharp]\label{rem:limiting-schur-mode}
The universal finite lower bound has leading constant
\(1/(2\sqrt2\pi)\), whereas the discrepancy upper proof does not optimize
its constant.  \Cref{thm:canonical-phase} proves that one explicit family
has a larger guaranteed constant, but it does not raise the minimum over all
words.  We do not claim that the normalized extrema converge, that the
universal lower constant is optimal, or that extremizing words are known.
The exact order \(\Theta(\sqrt q)\) applies to the extrema over words.
\end{remark}

\begin{remark}[Asymptotic limitation of Schur-power certificates]
\label{rem:schur-cap}
The proof of \Cref{thm:sqrt-intro} obtains a contradiction to
\(T_u+\alpha I\succeq0\) by showing that a finite expression
\[
 \sum_{j=1}^r\langle S_j,(T_u+\alpha I)^{\circ j}\rangle
\]
is negative for every word, where the positive semidefinite matrices \(S_j\)
do not depend on the word (here \(r=2\), and the matrices encode the mask and
the test vector).  Call an argument of this form a word-independent
Schur-power certificate.  Such certificates cannot improve the leading
constant in \Cref{thm:sqrt-intro}.  Let \(\mu\) be the product measure on
\(\{0,1\}^{q-1}\) with \(\mu(u_k=1)=1-k/q\).  Writing \(t=k/q\), we have \(\E_\mu d_k=0\) and
\(\E_\mu d_k^2=t(1-t)\), so
\(\E_\mu(T_u+\alpha I)=\alpha I\) and
\(\E_\mu(T_u+\alpha I)^{\circ2}=V+\alpha^2I\), while for \(j\ge3\),
\(\E_\mu(T_u+\alpha I)^{\circ j}\) is \(\alpha^jI\) plus the Toeplitz
matrix of \(2^{-j}\E_\mu d_k^j\), whose norm is at most
\(2^{1-j}\sum_kt(1-t)\le q/(3\cdot2^j)\) because
\(|\E_\mu d_k^j|\le t(1-t)\).  Hence, if
\(\alpha\ge\max\{[8q\sin^2(\pi/q)]^{-1/2},(q/24)^{1/3}\}\), every
\(\E_\mu(T_u+\alpha I)^{\circ j}\) is positive semidefinite by
\eqref{eq:V-spectrum}, and averaging the certificate over \(\mu\) gives a
contradiction.  For all sufficiently large \(q\), the first term in the
displayed maximum dominates the second.  Since \eqref{eq:finite-simple}
exceeds \([8q\sin^2(\pi/q)]^{-1/2}-\frac14\), the theorem is then optimal to
within an additive \(1/4\) among all such certificates.  Thus replacing the
word-independent masks or test vectors within this framework cannot improve
the leading asymptotic constant.  An improvement requires an ingredient
outside this certificate class, such as a word-dependent witness.
\end{remark}

One question is whether the canonical word has a bounded normalized
matrix norm \(\|T_u\|/\sqrt q\).  The third-root calculation controls
a derivative at a periodic grid point.  A large derivative forces a
large value somewhere on the circle, but the matrix samples only
the odd half-grid.  A second question is whether the negative minimum
of the canonical cosine sum can itself grow faster than \(\sqrt q\).
The one-sided moment bound and the two-sided resonance estimate leave
this distinction open.

\FloatBarrier
\section*{Declarations}
\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Astra (OpenAI Codex)
and Fable (Claude Code) to assist with mathematical exploration,
proof drafting, manuscript revision and verification code.
After using these tools, the author reviewed
and edited the content as needed and takes full responsibility for
the content of the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The proofs are analytical. The diagram illustrates the grid identities.
No external data or computational certificates are required.

\end{document}